\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=25mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs,enumitem,fancyhdr}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{19,63,87}
\definecolor{accent}{RGB}{0,109,107}
\definecolor{clay}{RGB}{147,64,31}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Ellipticity and the classification of positive conjugacy classes in Weyl groups},pdfauthor={Yifeng Zhang},bookmarksdepth=2}
\setlist{itemsep=2pt,topsep=5pt}
\newcommand{\keepblock}[1]{%
  \par\penalty-100\begingroup
  \dimen0=\dimexpr\pagegoal-\pagetotal\relax
  \ifdim\dimen0>0pt
    \ifdim\dimen0<#1\relax\newpage\fi
  \fi\endgroup}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\HH}{\mathcal H}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\vac}{\lvert\varnothing\rangle}
\newcommand{\av}[1]{\langle #1\rangle}
\numberwithin{equation}{section}
\title{\bfseries Ellipticity and the classification of\\ positive conjugacy classes in Weyl groups}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle
\vspace{-2.4em}

\begin{abstract}
Lusztig associates a two-sided Hecke trace polynomial to each
conjugacy class of a finite Weyl group.
A class is positive if all coefficients are nonnegative, as happens
for every regular elliptic class.
We prove that every nonidentity positive class in an irreducible
Weyl group is elliptic and locate the first negative coefficient
for every nonidentity nonelliptic class in the classical types.
For elliptic classes in types \(B,C,D\) we give a partition criterion
that reduces positivity to polynomial inequalities on integer intervals,
with the number of intervals and the degrees bounded in terms of the
number of parts alone.
\end{abstract}

\section{Introduction}\label{intro}

Let \(W\) be a finite Weyl group acting on its real reflection space \(V\).
Fix a set \(S\) of simple reflections. We call \(W\) irreducible when its
reflection representation is irreducible. The length \(\ell(x)\) of \(x\in W\)
is the least number of simple reflections in a word for \(x\).
For an indeterminate \(q\), write \(\HH(W)\) for the Hecke algebra
with basis \(T_x\), \(x\in W\), and relations
\[
 (T_s-q)(T_s+1)=0\quad(s\in S),\qquad
 T_xT_y=T_{xy}\quad\text{if }\ell(xy)=\ell(x)+\ell(y).
\]
For a conjugacy class \(C\), let \(C_{\min}\) be its set of shortest
elements. Following Lusztig \cite[\S1]{positive}, define
\[
 N_C(q)=\Tr_{\HH(W)}(h\longmapsto T_whT_{w^{-1}}),\qquad w\in C_{\min}.
\]
The polynomial is independent of the choice of \(w\)
\cite[\S1(a)]{positive}, \cite[Theorem~3.1]{HN}.
At \(q=1\) it counts the elements commuting with \(w\).
We study the signs of its coefficients.
With \(\NN=\{0,1,\ldots\}\), call \(C\) \emph{positive} if \(N_C\in\NN[q]\).
We follow \cite[\S3]{problems} in including the identity class,
whose polynomial is \(|W|\). The original definition
\cite[\S1]{positive} excludes it.

A class is \emph{elliptic} if its elements have zero fixed space in \(V\).
An element is \emph{regular} in Springer's sense \cite{Springer} if it has
a complex eigenvector outside all reflecting hyperplanes.
Lusztig proved positivity for regular elliptic classes and listed
the other positive classes in the exceptional types and in \(B_5,B_6\)
\cite[\S\S3--4]{positive}. He predicted that every nonidentity
positive class in an irreducible Weyl group is elliptic
\cite[\S4]{positive}. In his later formulation
\cite[\S3, Problem~(d)]{problems} he recorded the classification
in type \(A\) and in the exceptional types, and asked for a list
in types \(B\) and \(D\) in arbitrary rank. Carter's description
of conjugacy classes \cite{Carter} and Lusztig's tables of elliptic
classes \cite{unipotent,smallclasses} give the parametrizations
we use.

Two approaches to the trace will be useful. The constancy of Hecke
characters on \(C_{\min}\) goes back to Geck and Pfeiffer
\cite{GP93,GP}. Geck and Michel \cite[\S4]{GM} used factorizations
of braid powers to constrain the eigenvalues of a shortest
representative. He and Nie \cite[\S5]{HN} obtained such factorizations
from the angles of the reflection representation. We use the
derivative of a braid power at \(q=1\) to attach the trace at each
exponent to a subspace of the ordinary group algebra. This leads
to a proof of ellipticity in the exceptional types independent of
the list of positive classes.

Ram's Frobenius formula \cite{Ram} underlies the character theory
in type \(A\). The bitrace formula of Halverson, Leduc and Ram
\cite[Theorem~2.1]{HLR}, also proved by Jing and Liu
\cite[Theorem~5.1]{JL}, implies strict negativity of the linear
coefficient outside the two positive classes. In type \(B\) the
multiple bitrace of Jing and Liu \cite[(8.3)--(8.6)]{JLC} on
Shoji's standard elements \cite{Shoji} gives our trace up to
normalization when all cycles are positive. For general signed
cycles we use the seminormal representations of Hoefsmit \cite{Hoef}
and Ariki and Koike \cite{AK} and the character rules of Halverson
and Ram \cite{HR,HR98}. In type \(D\) the correction comes from
the split character difference \cite[Theorem~4.35]{HR}.
Stanley's operators on Young's lattice \cite{Stanley} handle fixed points.

For elliptic classes we combine bead moves \cite{Fayers,Wildon}
with the infinite wedge commutator of Okounkov and Pandharipande
\cite[(2.8)]{OP}. Commuting the operators as in \cite{Johnson,BSSZ}
gives a denominator depending only on the number of cycles and
leads to a test by residue classes. For the general use of short
rational generating functions see \cite{BW}.

The companion paper \cite{Z2} studies the partition criterion,
including small numbers of parts, strong decrease and dilations.
The geometric interpretation of the trace is studied in \cite{Z3}.
The proofs here do not require their results.

In type \(A_{n-1}\) we use permutations of \(n\) letters. In types \(B_n,C_n\)
we use permutations with signs on the letters, and in \(D_n\), \(n\ge4\),
we require an even number of minus signs. A cycle is negative if the
product of the signs around it is \(-1\), and positive otherwise.
When all cycles are negative, write their lengths as a partition
\(\lambda=(\lambda_1\ge\cdots\ge\lambda_r>0)\) of \(n\).
Denote this class by \(C_\lambda\). In type \(D\) we require \(r\) even.
Set \(q=v^2\), put \(\delta=1\) in \(B,C\) and \(\delta=0\) in \(D\), and write
\[
 L_\delta=\sum_{i=1}^r(2i-1)\lambda_i-(1-\delta)r,\quad
 \kappa_\delta=2^{1-\delta},\quad N_\lambda^\delta=N_{C_\lambda}.
\]
Here \(L_\delta\) is the minimum length in \(C_\lambda\).
We use \([q^j]F\) for the coefficient of \(q^j\) in \(F\)
and \(\lcm\) for least common multiple.

\begin{theorem}[Main results]\label{main}
Let \(W\) be irreducible and let \(C\ne\{1\}\).
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.6em]
\item If \(C\) is positive then it is elliptic. In type \(A_{n-1}\)
the only positive nonidentity class consists of the \(n\)-cycles.
Every other nonidentity class in this type has \([q]N_C<0\).
\item In types \(B,C,D\), the presence of any positive cycle excludes positivity.
If some positive cycle has length at least two, then \([q]N_C<0\).
If the positive cycles are all singletons and there is at least one,
let \(r\) count the negative cycles. The first negative coefficient
has degree \(r\), except in type \(D\) with a negative singleton,
when it has degree \(r-1\).
\item For an all-negative type put \(M=4\lcm(1,\ldots,r)\).
There is a recursion on the parts producing integers \(c_\beta\)
of finite support, with the number of terms bounded in terms of \(r\)
alone, such that
\[
 \kappa_\delta N_\lambda^\delta(v^2)
      =\frac{\sum_\beta c_\beta v^\beta}{(1-v^M)^r}.
\]
For each even integer \(b\) with \(0\le b<M\) put \(t_\beta=(\beta-b)/M\)
for \(\beta\equiv b\pmod M\). The class is positive precisely when
\[
 \sum_{\substack{\beta\equiv b\pmod M\\t_\beta\le x}}
 c_\beta\binom{x-t_\beta+r-1}{r-1}\ge0
 \qquad(0\le b+Mx\le4L_\delta,\ x\in\ZZ)
\]
for all such \(b\). It suffices to test the endpoints of finitely
many integer intervals and the integers adjacent to critical points
of nonconstant polynomials of degree at most \(r-1\).
The number of tests is bounded in terms of \(r\) alone.
\end{enumerate}
\end{theorem}

\keepblock{9\baselineskip}
Section~\ref{foundations} sets out the length formulas, the braid
factorization and the character rules.
Section~\ref{tableaux} derives the trace formula for signed cycle
types, including the correction for split classes in type \(D\).
Sections~\ref{shifts} and~\ref{arithmetic} derive the recursion
and prove \textup{(C)}.
Section~\ref{mixed} proves \textup{(B)} and the type \(A\)
assertion of \textup{(A)}. Section~\ref{parabolic} relates the
trace to an operator on the group algebra and compares coefficients
on parabolic subgroups. Section~\ref{exceptional} uses this
comparison to complete the proof of \textup{(A)}.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\textbf{AI disclosure.}
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\end{minipage}
\par

\section{Preliminary}\label{foundations}

We use reduced crystallographic root systems, as in
\cite{Hum,GP}. The reflection space is the real span of the roots,
with its invariant inner product \((\, ,\, )\). The roots on each root
line are a pair \(\{\alpha,-\alpha\}\), and the reflection in the
perpendicular hyperplane is
\(s_\alpha x=x-\langle\alpha^\vee,x\rangle\alpha\), where
\(\alpha^\vee=2\alpha/(\alpha,\alpha)\).
The simple roots form a basis such that every root has coefficients
of one sign, and the associated simple reflections form \(S\).
The positive roots have nonnegative coefficients.
The fundamental weights are the basis paired dually to the simple
coroots. The diagram joins noncommuting simple reflections, with
edge label the order of their product, omitted for order three.
A diagram with no higher edge label is called simply laced.
A Coxeter element is a product of all the simple generators, each
used once. For an irreducible finite Weyl group of rank \(n\) with
\(N\) root lines the Coxeter number is \(2N/n\) \cite[Ch.~3]{Hum}. Irreducibility means
that the diagram of the simple reflections is connected.
We work over \(\mathbb Q(q)\) and extend scalars when taking matrix
realizations. Specializations at positive real \(q\) use the same
standard basis and the specialized multiplication rules.

\subsection{Chambers and multiplication}\label{chamberfacts}
A mirror is a reflecting hyperplane. A chamber is a connected component
of their complement. The fundamental chamber \(C_0\) is defined by
positive inner products with all simple roots. The number of mirrors
separating two chambers \(A,B\) is denoted by \(d(A,B)\).
We use the chamber and length results of
\cite[\S\S1.6--1.10, 1.12--1.14]{Hum}.
The action on chambers is simply transitive, and
\(\ell(x)=d(C_0,xC_0)\). A word of this least length is called reduced.
Its successive prefixes cross distinct mirrors, precisely the separating
mirrors. A right descent of \(x\) is a generator \(s\) with
\(\ell(xs)<\ell(x)\), equivalently \(x\alpha_s\) is negative.
Left descents are right descents of \(x^{-1}\). Reduced words for the
same element differ by braid relations, which replace an alternating
string in \(s,t\) of length \(\operatorname{ord}(st)\) by the other one
\cite[Theorem~3.3.1]{BB}.

For \(J\subseteq S\) the subgroup \(W_J\) generated by \(J\) is the
standard parabolic subgroup on \(J\), with the same length on its
elements. Its root system consists of the roots in the span \(V_J\)
of the corresponding simple roots. A point of the closed fundamental
chamber has stabilizer \(W_J\) if it lies on exactly the simple walls
in \(J\). Every orbit meets the closed chamber. Every coset \(xW_J\)
has a unique shortest element \(y\), characterized by having no right
descents in \(J\), and \(\ell(yu)=\ell(y)+\ell(u)\) for \(u\in W_J\).
See \cite[\S2.4]{BB} for this parabolic decomposition. The
unique longest element of \(W_J\) takes all its positive roots to
negative roots. It has square one and permutes the generators in \(J\)
by conjugation.

For parameters \(q_s\) constant on conjugacy classes of generators
we use the multiplication rule of \cite[Ch.~8]{GP}
\[
 T_sT_x=
 \begin{cases}
 T_{sx}&\ell(sx)>\ell(x),\\
 (q_s-1)T_x+q_sT_{sx}&\ell(sx)<\ell(x).
 \end{cases}
\]
The right rule follows by the anti-involution \(T_x^*=T_{x^{-1}}\).
We take \(q_s=q\) except for one auxiliary algebra specified below.
The rules give \(N_C\in\ZZ[q]\) and
\(N_C(1)=|Z_W(w)|\), where \(Z_W(w)\) is the centralizer.
At invertible parameters \(T_s^{-1}=q_s^{-1}(T_s+1-q_s)\).
For any two shortest elements of one conjugacy class, the associated
standard basis elements are conjugate by units over the parameter
field. This follows from \cite[Theorem~3.1(2)]{HN} with trivial
twisting and \cite[8.2.6(b)]{GP}. For the two-sided trace one can conjugate
the two multipliers independently by a change of variables
\(h\mapsto U h V^{-1}\), since the inverses also have minimum length
in their class. Thus \(N_C\) is well defined, even after specialization
at \(q=0\) by polynomiality.

\begin{example}
In rank one, \(\HH(A_1)\) is commutative and \(T_s\) has eigenvalues
\(q,-1\) on the regular module. Thus \(N_{\{s\}}=1+q^2\). The trace
polynomial of a direct product is the product of those of the factors,
by tensoring the standard bases. In \(A_1\times A_1\), the class
of \((s,1)\) has polynomial \(2(1+q^2)\) and a fixed line. This explains
the irreducibility assumption in Theorem~\ref{main}.
\end{example}

\subsection{Eigenangles and braid powers}\label{angleprep}
The positive braid monoid on \(S\) is generated by \(S\) subject
only to the braid relations. Its element \(\underline{x}\) represented
by any reduced word for \(x\) is the braid lift of \(x\).
For fixed \(w\in W\) decompose \(V\) into the real orthogonal eigenspaces
\(E_i\) of \(w+w^{-1}\) in increasing order of the corresponding angles,
\[
 (w+w^{-1})|_{E_i}=2\cos(2\pi t_i)I,\qquad
 0\le t_1<\cdots<t_b\le\tfrac12,\qquad t_0=0.
\]
Thus a conjugate pair of complex eigenvalues gives one real space.
Set \(F_0=0\), \(F_i=E_1+\cdots+E_i\) and let \(K_i\) fix \(F_i\)
pointwise. For a root line \(a\) write \(t_a\) for the first \(t_i\)
such that \(a\) is not perpendicular to \(E_i\).
Here and below a subscript denoting a root line is distinguished from
the integer index of a space.

We use the following specialization of the good position theorem of
He and Nie \cite[Theorem~5.2 and Proposition~5.3]{HN}, in the untwisted
case with angles \(2\pi t_i\).
Choose \(v_i\in E_i\) so that \((v_i,\alpha)\ne0\) whenever the
line of \(\alpha\) is first detected at \(i\). The chamber of
\(v_1+\varepsilon v_2+\cdots+\varepsilon^{b-1}v_b\) for sufficiently
small \(\varepsilon>0\) is in good position. In fact the partial sum
through \(i\) lies on precisely the mirrors containing \(F_i\) and
in the closure of the chosen chamber. This gives the required regular
point of \(F_i\) at each stage. Conjugate the chamber to \(C_0\) and
transport \(w\) with it. All \(K_i\) are then standard parabolics.
The resulting \(w\) is shortest in its class and, writing \(d\) for
its order and \(u_i\) for the longest element of \(K_i\), we have
\begin{equation}\label{goodpower}
 \underline{w}^{\,d}=\prod_{i=1}^b
     \bigl(\underline{u}_{i-1}^{\,2}\bigr)^{d(t_i-t_{i-1})}.
\end{equation}
The full sequence is admissible since \(F_b=V\).
Repeated subgroups combine adjacent powers, and \(dt_i\) is integral.
In particular the formula is valid when \(t_1=0\).
Counting letters in \eqref{goodpower} gives
\begin{equation}\label{wallcount}
 \ell_{\min}(C)=2\sum_{a}t_a.
\end{equation}
Indeed, a root line occurs in \(K_{i-1}\) until its first detection,
so its cumulative weight on the right of \eqref{goodpower} is \(2dt_a\).

\subsection{Exceptional types and the known positive classes}
We use the classification of irreducible crystallographic reflection
groups \cite[Ch.~2]{Hum}, \cite{Carter}. Besides the
classical types \(A,B=C,D\), these are \(E_6,E_7,E_8,F_4,G_2\).
A simply laced connected diagram is a path, or it has one branching vertex
with three arms. Types \(D_n\) have arm lengths \(1,1,n-3\).
The diagrams \(E_n\) have three arms of lengths \(1,2,n-4\).
For \(n=6,7,8\) the respective numbers of root lines are
\(36,63,120\) \cite[Lemma~1.2 and Table~3]{CFW}.
In our application only \(E_6,E_7\) occur as exceptional connected
proper parabolic factors. We use the ordinary list of pairs
\((\ell_{\min},\det(XI-w))\) for their elliptic classes
\cite[\S\S0.2, 4.3]{unipotent}, also given in
\cite[\S\S0.2, 2.3]{smallclasses}.
The pairs are reproduced in Section~\ref{exceptional}. Here
\(\Phi_j(X)\) denotes the polynomial with roots the primitive \(j\)-th
roots of unity. The positive-class condition plays no role in this list.

For comparison we give the exceptional part of the classification
in a form that separates the previously known list from the support
argument of Sections~\ref{parabolic}--\ref{exceptional}. By Springer
\cite[Theorem~4.2 and p.~170]{Springer}, there is at most one
regular elliptic class of a
given order in each irreducible type. The following complete
list is due to Lusztig \cite[\S\S3--4]{positive}, \cite[\S3]{problems}. The middle column gives
the orders of the regular elliptic classes. We specify the other classes
by their characteristic polynomials on \(V\). The identity is omitted.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Type & Regular elliptic orders & Additional positive classes\\
\midrule
\(E_6\) & \(3,6,9,12\) & None\\
\(E_7\) & \(2,6,14,18\) &
\(\Phi_{12}\Phi_6\Phi_2,\ \Phi_{10}\Phi_6\Phi_2,\ \Phi_{10}\Phi_2^3,\)\\
 & & \(\Phi_8\Phi_4\Phi_2,\ \Phi_4^2\Phi_2^3\)\\
\(E_8\) & \(2,3,4,5,6,8,10,12,15,20,24,30\) &
\(\Phi_{18}\Phi_6,\ \Phi_{18}\Phi_2^2,\ \Phi_9\Phi_3,\ \Phi_{14}\Phi_2^2\)\\
\(F_4\) & \(2,3,4,6,8,12\) & None\\
\(G_2\) & \(2,3,6\) & None\\
\bottomrule
\end{tabular}
\end{center}
We do not use this positivity list to prove ellipticity.
For example, \(\Phi_{12}\Phi_6\Phi_2\) labels a positive class of
\(E_7\) of order \(12\), which is absent from the middle column.
We will see that the class of the same element in \(E_8\) has
a negative coefficient of degree three.

Write \(e_i\) for the standard orthonormal coordinate vectors.
In the coordinate model of \(F_4\) the roots are \(\pm e_i\pm e_j\)
for \(i<j\), the signed coordinate vectors, and
\((\pm e_1\pm e_2\pm e_3\pm e_4)/2\), with independent signs.
For \(E_8\) one uses the analogous pair roots in eight dimensions
and the half sums with an even number of minus signs
\cite[Ch.~2]{Hum}, \cite[\S2]{Winter}. These coordinates describe
the permutation modules in Section~\ref{exceptional}.

\subsection{Signed cycle representatives}\label{signedwords}

The group \(A_{n-1}\) is the adjacent-interchange system
on the zero-sum hyperplane in \(\RR^n\), \(B_n\) adds a sign change on
the first coordinate in \(\RR^n\), and \(D_n\) uses interchanges and
the signed interchange of the first two coordinates. Their mirrors
are respectively the equality walls, all pair and coordinate walls,
and all pair walls \(x_i=\pm x_j\). These assertions also follow by
conjugating the given simple mirrors by the generated permutations and
sign changes.
Take the fundamental chamber \(x_1<\cdots<x_n\) on the zero-sum
space in \(A\), and \(0<x_1<\cdots<x_n\) in \(B\). In \(D\)
use \(|x_1|<x_2<\cdots<x_n\). Type \(C\) has the Coxeter
system of \(B\).

In \(B_n\) write \(t\) for the sign change on coordinate \(1\)
and \(s_i\) for the adjacent interchange \(i,i+1\). In \(D_n\) the
generators are \(s_1'=ts_1t,s_1,s_2,\ldots,s_{n-1}\).
We use the signed cycle classification and minimum representatives
of Geck and Pfeiffer \cite[\S3.4, especially Propositions~3.4.7
and~3.4.12]{GP}. See also \cite[Proposition~2.7(i)--(ii)]{Hart}
for the splitting and ellipticity criteria.
The positive cycle lengths \(\mu_1,\ldots,\mu_k\) and the negative
cycle lengths \(d_1\le\cdots\le d_r\) parametrize the \(B_n\)-classes.
A class lies in \(D_n\) if and only if \(r\) is even. It splits
into two \(D_n\)-classes exactly when \(r=0\) and all \(\mu_i\)
are even. Conjugation by \(t\) then interchanges the two classes
and permutes the simple generators of \(D_n\). It therefore
preserves both length and the trace polynomial.

A signed cycle of length \(d\) and sign \(\sigma\) has characteristic
polynomial \(X^d-\sigma\), by placing the only possible minus sign
on the closing edge. Thus the dimension of the fixed space is \(k\)
in \(B,C,D\) and \(k-1\) in the zero-sum representation in \(A\).
For types \(B,D\) we use the minimum lengths in
\cite[Corollaries~3.4--3.5]{HartMax}. In type \(A\) a transposition
changes the number of cycles by one, and disjoint consecutive
cycle words attain the lower bound \(n-k\). Thus
\[
 \begin{aligned}
   \ell_{B,\min}
     &=\sum_{i=1}^r\left(d_i+2\sum_{j<i}d_j\right)
                       +\sum_{i=1}^k(\mu_i-1),\\
   \ell_{D,\min}&=\ell_{B,\min}-r\quad(r\text{ even}),\qquad
   \ell_{A,\min}=\sum_{i=1}^k(\mu_i-1)\quad(r=0).
 \end{aligned}
\]

To read off these formulas, use the minimum words of \cite[\S3.4]{GP} in our numbering. Take the negative blocks
first in increasing order, followed by the positive blocks. After \(m\) symbols the negative block of size
\(d\) uses the word \(s_m\cdots s_1t s_1\cdots s_{m+d-1}\), where
the initial descending string is empty for \(m=0\). This is the sign
change of coordinate \(m+1\) followed in the product by the ordinary
cycle word \(s_{m+1}\cdots s_{m+d-1}\), the latter alone giving the
positive block. The concatenation has exactly the length computed
above in type \(B\), and in type \(A\) if all cycles are positive.
For even \(r\) push all occurrences of \(t\) to the right, replacing
\(s_1\) by \(s'_1\) when an odd number of \(t\)'s passes it.
They cancel in pairs, leaving a word of the computed type \(D\)
minimum length. For all-negative types this gives \(L_\delta\),
also in \cite[\S\S2.2--2.3]{unipotent} with the coordinates reversed.
Any order of the positive lengths has the same count and the same
signed type, hence still gives a minimum representative. In a split
class use its image under conjugation by \(t\) for the second class.

For an auxiliary type \(B\) algebra set \(q_t=1\), so that
\(T_0=T_t\) has parameters \(Q_1=1,Q_2=-1\) and \(T_t^2=1\).
We put \(T_i=T_{s_i}\) for \(1\le i<n\) throughout.
We use the type \(D\) embedding of \cite[\S4]{HR},
\cite[\S3, (3.2)]{HR98} at \(T_0^2=1\). It takes the ordinary
generators to \(T_i\) and \(T_{s'_1}\) to \(T_0T_1T_0\).
Its image is the fixed algebra of the involution
\(\theta(T_0)=-T_0,\ \theta(T_i)=T_i\) for \(i>0\). Indeed, moving
the \(T_0\)'s to the right writes every even word in the displayed
generators. In particular the ordered type \(B\) word for even \(r\)
and its reversal give the images of the corresponding reduced
type \(D\) words by the same cancellation as above.

\begin{example}\label{exlength}
In \(B_5\) take negative cycles of lengths \(1,2\) and a positive
two-cycle. The word \(t\,s_1t s_1s_2\,s_4\) has length \(6\). In \(D_5\)
it becomes \(s'_1s_1s_2s_4\), of length \(4\). The positive block gives one fixed direction.
\end{example}

\subsection{Characters and diagrams}\label{charconv}
Representations of finite groups are over \(\mathbb C\). We use
complete reducibility, Schur's lemma, the tensor product description
of the simple modules of a direct product and Frobenius reciprocity
\cite[\S\S1.3--1.4, 2.1--2.2, 3.2 and Theorem~13]{Serre}.
In particular the multiplicity of a simple \(G\)-module \(E\)
in \(\mathbb C[G/H]\) is \(\dim E^H\), where \(E^H\) is the
subspace fixed by \(H\). We write
\(\varepsilon(x)=(-1)^{\ell(x)}=\det_V x\) for the sign character.
For a split semisimple algebra the trace of \(h\mapsto AhB\)
is the sum of \(\chi(A)\chi(B)\) over its simple characters,
by evaluating on matrix units in each matrix summand.
For the equal-parameter Hecke algebra we use Lusztig's identity
\cite[\S1(a)]{positive}
\[
                         N_C(q)=\sum_\chi\chi(T_w)^2
                         \qquad(w\in C_{\min}).
\]

In type \(A\) a second expression is useful. For cycle lengths
\(\mu=(\mu_1,\ldots,\mu_k)\) let \(\mathcal M_\mu\) be the set of
\(k\times k\) nonnegative integer matrices with both row and
column sums \(\mu\). Put \(s(M)=\#\{(i,j):m_{ij}>0\}\),
\(I_d(t)=1+t+\cdots+t^{d-1}\) for \(d\ge1\), and write
\(N^A_\mu\) for the corresponding trace polynomial. The bitrace
formula \cite[Theorem~2.1]{HLR}, \cite[Theorem~5.1]{JL}
specializes to
\begin{equation}\label{bitraceA}
 N^A_\mu(q)=\sum_{M\in\mathcal M_\mu}
   (q-1)^{2(s(M)-k)}
   \prod_{i,j:\,m_{ij}>0} I_{m_{ij}}(q^2).
\end{equation}
Indeed a minimum word and its inverse have the same cycle lengths
and the same character values. The two arguments in the bitrace
can therefore both be taken to be the usual consecutive cycle word.

For the classical groups we will use Young diagrams. A partition is
drawn with left-justified rows of weakly decreasing lengths, from top
to bottom. A bipartition is an ordered pair of such diagrams. The size
\(|\rho|\) counts boxes. The content of box \((i,j)\) is \(j-i\).
If \(\tau\subseteq\rho\), the set of added boxes \(\rho/\tau\) is
called a skew diagram, component by component for bipartitions.
A ribbon is a nonempty edge-connected skew diagram with no
\(2\)-by-\(2\) square. Its height is the number of occupied rows
minus one.

Young's lattice is the set of partitions ordered by containment.
On the vector space with orthonormal basis the pairs of diagrams
let \(U\) add a box in either diagram, summing over all choices,
and let \(D=U^*\) remove one. For one copy of Young's lattice the
commutator of removal and addition is the identity. On the product
the two copies commute, so \(DU-UD=2I\)
\cite[Corollary~1.4 and Theorem~2.2]{Stanley}.

For type \(A\) take one diagram \(X\) with \(Q_1=1\).
For type \(B\) take two diagrams \(X,Y\) with
\((Q_1,Q_2)=(q,-1)\) or \((1,-1)\), the latter for the auxiliary
algebra. Box \((i,k)\) of diagram \(j\) has residue \(Q_jq^{k-i}\).
A standard filling uses \(1,\ldots,n\) once in total, in increasing
order along each row and column of each diagram.

We use Hoefsmit's seminormal representations \cite{Hoef} in
the conventions of Ariki and Koike
\cite[\S3, especially Remark~3.15 and Proposition~3.16]{AK}
and Halverson and Ram \cite[Theorems~2.8 and 3.3]{HR}. Their simple modules have
the indicated shapes of total size \(n\) as labels and the standard
fillings of each shape as a basis. The relevant semisimplicity
condition \cite[Theorem~3.2 and Corollary~3.3]{Mathas} holds over
the parameter field and at every real \(q>0\). Indeed the sums
\(1+q+\cdots+q^{i-1}\), \(1\le i\le n\), and, in type \(B\),
the factors \(q^a Q_1+1\), \(-n<a<n\), are nonzero.

Here are the matrix conventions needed in Section~\ref{parabolic}.
In type \(B\), \(T_0\) acts by the residue of the box containing \(1\).
If entries \(i,i+1\) have residues \(x,y\), the diagonal coefficient
of \(T_i\) and the square of its coefficient for interchanging them
are
\[
 A(x,y)=\frac{(q-1)y}{y-x},\qquad
 B(x,y)^2=(q-A(x,y))(1+A(x,y)).
\]
Use the symmetric choice of off-diagonal coefficients, allowed by
\cite[Remark~3.15]{AK}. An illegal swap has coefficient zero. For
a legal swap, \(u=y/x\) is negative or equals \(q^l\) with
\(|l|\ge2\), since boxes of the same diagram that can be interchanged
are incomparable. For \(q>0,\ q\ne1\),
\[
                  B(x,y)^2=\frac{(u-q)(qu-1)}{(u-1)^2}>0 .
\]
To see that the positive roots work simultaneously, start from
the basis of \cite[(2.3) and Theorem~2.4]{HR98}. After multiplying
their ordinary generators by \(q^{1/2}\), the coefficient of a
legal swap is \(c(x,y)=1+A(x,y)\). The reverse coefficient is
\(c(y,x)=q-A(x,y)\), so their product is \(B(x,y)^2\).
Fix a reference filling and read boxes in order of their entries.
Rescale the basis vector of any filling by the product of
\(c(x,y)/B(x,y)\) over pairs of boxes whose order has reversed,
using the reference order for \(x,y\) and taking \(B>0\).
Such pairs are incomparable. An adjacent swap changes only one
factor, and reversal takes its reciprocal. Thus the rescaling
is independent of any path and the new coefficient in each
direction is \(B(x,y)\). The matrices are real symmetric.
At \(q=1\)
the diagonal entry has limit \(0\) across diagrams and \(1/l\)
for \(u=q^l\) within one diagram, including \(l=\pm1\) for
adjacent boxes in a row or column. Thus all matrices extend
continuously and every legal swap retains a nonzero coefficient.

For clarity about the labels at \(q=1\), set \(L_1=T_0\)
in type \(B\), \(L_1=1\) in type \(A\), and
\(L_{i+1}=q^{-1}T_iL_iT_i\). The eigenvalue of \(L_i\)
is the residue of box \(i\) \cite[Proposition~3.16]{AK},
\cite[Proposition~2.7]{HR98}. At \(1\) the element \(L_i\)
is a coordinate sign change or the identity, so
\((L_i^2-1)/(q-1)\) is regular there in the standard basis.
For \(Q_1=1\) it records twice the content at \(1\), while \(L_i\)
records the diagram. These data distinguish all fillings, since
addable boxes in a single diagram have distinct contents.
Interpolation gives the individual diagonal matrix units. Swaps
then give all matrix units within a shape, since linear extensions
are connected by adjacent interchanges of incomparable elements
(move the first desired entry to the front and repeat).
The dimensions are unchanged from the generic algebra, so these
specialized modules give all simple modules without repetitions.
The family \(Q_1=q\) has the same limiting generator matrices,
since within a diagram only ratios of residues enter and across
diagrams the ratio tends to \(-1\).

At \(Q_1=1\), the involution \(\theta\) interchanges the two
diagrams, since negating every residue leaves \(A,B\) unchanged.
Restriction to type \(D\) identifies the two orders of an unequal
pair. For \((\alpha,\alpha)\) it gives two simples on the eigenspaces
of the tableau interchange \(\Omega\), with eigenvalues \(+1,-1\)
\cite[Proposition~4.8 and Theorem~4.9]{HR}. In fact the fixed
algebra on two exchanged matrix summands is one matrix algebra,
and on a fixed summand it is the centralizer of \(\Omega\).
The two eigenspaces are independent of \(q\) and both occur since
the interchange fixes no filling. These descriptions apply also
at \(q=1\), and the fork generator \(T_0T_1T_0\) is symmetric.

\subsection{Cycle weights in the character rule}\label{blocks}
For a cycle of length \(d\) after \(m\) letters put
\[
 C_{m,d}=T_{m+1}\cdots T_{m+d-1},\qquad
 B_{m,d}=q^m L_{m+1}C_{m,d}.
\]
The first product is used for a positive cycle and the second for
a negative one. In particular \(C_{m,1}=1\), whereas
\(B_{m,1}=q^m L_{m+1}\). We use the singleton convention in
\cite[(2.9)--(2.11)]{HR98}. The value \(1\) in the singleton
line of \cite[(2.12)]{HR} applies only to the positive block. The ordered product of blocks is
the standard basis element for the minimum word of
Section~\ref{signedwords}.

By the Murnaghan--Nakayama rules
\cite[Theorems~2.20, 2.22 and 3.4]{HR},
\cite[Theorems~2.15 and 2.17]{HR98}, the character value
is the sum over chains of shapes from the empty shape to the
character label, multiplying the weights of the successive additions.
The endpoints of a block are \(m+1,m+d\), so the added skew
diagram \(D\) has size \(d\), the difference of the cumulative
sizes. This is the increment used in
\cite[Proposition~2.12 and the proof of Theorem~2.15]{HR98}.
In the statements of \cite[Theorem~2.20]{HR} and
\cite[Theorem~2.15]{HR98} one should accordingly subtract the
preceding endpoint when reading the size of an increment.
Write \(h_D,v_D\) for the numbers of horizontal and vertical
adjacent pairs and \(p\) for the number of edge-connected components,
keeping the two diagrams disjoint. The weights in our convention are
\begin{align}
 b_+(D;m)&=q^{h_D}(-1)^{v_D}(q-1)^{p-1}
    &&\text{if \(D\) contains no \(2\)-by-\(2\) square},\label{posblock}\\
 b_-(D;m)&=q^m(-1)^{v_D}x_{\mathrm{NE}}
    &&\text{if \(D\) is a single ribbon},\label{negblock}
\end{align}
and zero in the other cases. Here \(x_{\mathrm{NE}}\) is the
residue of the last box in the top occupied row, of maximum content.
In \eqref{posblock} one has \(h_D+v_D=d-p\). The weight multiplied
by \((-1)^{d-1}\) is therefore \((-q)^{h_D}(1-q)^{p-1}\).

To check the normalization, the ordinary generators of
\cite{HR,HR98} are \(v^{-1}T_i\), \(i>0\), with \(q=v^2\),
and their first generator in type \(B\) is \(T_0\). The positive
block acquires a factor \(v^{d-1}\), so
\(v^{h_D}(-v^{-1})^{v_D}(v-v^{-1})^{p-1}\) gives
\eqref{posblock}. The negative block acquires \(v^{2m+d-1}\).
On a ribbon, the corner quotient of \cite[Theorem~2.17]{HR98}
is \(q^{-h_D}x_{\mathrm{NE}}\). Indeed, take the first box of each
row in the numerator and the last box of each row except the top
one in the denominator, canceling common boxes. Dividing this
quotient by \(x_{\mathrm{NE}}\) leaves one ratio of the first
to the last residue in every row. It contributes \(q^{-1}\)
per horizontal edge. Since \(h_D+v_D=d-1\), this proves
\eqref{negblock}. The formulas specialize to our parameters
without poles.

\section{Two-sided traces for signed cycle types}\label{tableaux}

\subsection{Recursion for an arbitrary signed cycle type}\label{generalrec}
Order the negative
lengths increasingly and append all the positive lengths in any order.
Write \(\gamma_i\in\{+,-\}\) for the sign of block \(i\),
and \(m_i\) for the total size through step \(i\), starting
with \(m_0=0\). Put
\(F_0(\varnothing,\varnothing)=1\). For each pair \(\rho\) of size
\(m_i\), form
\[
 F_i(\rho)=\sum_{\substack{\tau\subseteq\rho\\|\tau|=m_{i-1}}}
      F_{i-1}(\tau)\,b_{\gamma_i}(\rho/\tau;m_{i-1}).
\]
Use \eqref{posblock} and \eqref{negblock} with \(Q_1=q\) in type
\(B\), and with \(Q_1=1\) for the auxiliary calculation.
If \(u\) is the number of blocks, the trace in either algebra is
\(\sum_\rho F_u(\rho)^2\). Indeed \(F_u\) gives the character
values, and reversing the reduced word transposes its matrix
by Section~\ref{charconv}. The matrix trace formula therefore
gives this sum of squares.

For comparison, let \(\mu\) be the partition of the lengths of
\(k\) positive cycles with no negative cycles. In the notation of Jing and Liu
\cite[\S2.2 and (8.3)--(8.6)]{JLC}, specialize to
two components, parameter \(v\) and \((u_1,u_2)=(Q_1,-1)\).
In Shoji's presentation \cite[\S3.6]{Shoji} cycles in the first
component use \(g_{i+1}=v^{-1}T_i\) in reverse order within each
block. The blocks commute and transposition preserves the trace.
Write \(\operatorname{mbtr}\) for the trace of left and right
multiplication by the two standard elements in \cite{JLC}.
Since each word has length \(n-k\), the sum of squares above is
\[
   q^{n-k}\operatorname{mbtr}\bigl((\mu,\varnothing),(\mu,\varnothing)\bigr).
\]
This comparison uses only the defining operators. For instance,
when \(n=1\) the first component gives the identity and the
bitrace is \(2\). For a negative cycle we use \(q^mL_{m+1}C_{m,d}\).
A cycle in the second component of \cite[\S2.2]{JLC} uses the
generator \(\xi_{m+d}\), which satisfies
\((\xi_{m+d}-u_1)(\xi_{m+d}-u_2)=0\). Thus the identification
for positive cycles does not directly apply.

In type \(A\) use one diagram and only the positive blocks.
This gives the character expansion of \eqref{bitraceA}.

\begin{example}[An \(n\)-cycle in type \(A\)]
In type \(A_{n-1}\) a single positive \(n\)-cycle contributes precisely
the hooks \((h+1,1^{n-h-1})\), with weights
\(q^h(-1)^{n-1-h}\), \(0\le h<n\). Hence
\[
 N^A_{(n)}(q)=I_n(q^2).
\]
\end{example}

\begin{example}[A disconnected addition]
In \(\mathfrak S_3\) place a singleton before a two-cycle. The final
shapes \((3),(2,1),(1,1,1)\) have respective weights \(q,q-1,-1\).
The two added boxes for \((2,1)\) meet only at a corner. This is
where the factor \(q-1\) arises, and
\(N^A_{(2,1)}=2-2q+2q^2\).
\end{example}

\subsection{The split correction in type D}\label{Dfull}

Assume \(n\ge4\). We first calculate the trace for every signed
cycle type in \(D_n\), including the case of a split class. This
also identifies the normalization for elliptic elements.

For a list of negative parts and positive parts \(\mu=(\mu_1,\ldots,\mu_k)\)
let \(M(q)\) denote the answer from Section~\ref{generalrec} with
\(Q_1=1\). Write \(N_C^D\) for the trace in the even signed group.

\keepblock{12\baselineskip}
\begin{theorem}\label{Dformula}
For any class in \(D_n\) the trace is
\begin{equation}\label{Dtrace}
 N^D_C(q)=\frac12
 \begin{cases}
 M(q)+(q+1)^{2k}N^A_{\mu/2}(q^2)
       &\text{if all cycles are positive and all lengths are even},\\
 M(q)&\text{otherwise}.
 \end{cases}
\end{equation}
In the first line \(\mu/2\) halves every length. The two classes
in this case have the same answer.
\end{theorem}

\begin{proof}
The restriction rule of Section~\ref{charconv} gives one trace
for each unordered pair of distinct diagrams, counted twice in
\(M(q)\). On an equal pair \((\alpha,\alpha)\) write \(a_\alpha\)
and \(b_\alpha\) for the two split character values. The contribution
of this pair to \(M(q)\) is \((a_\alpha+b_\alpha)^2\), whereas
its contribution in type \(D\) is
\[
 a_\alpha^2+b_\alpha^2=
 \tfrac12\bigl((a_\alpha+b_\alpha)^2+(a_\alpha-b_\alpha)^2\bigr).
\]
There are no equal pairs for odd \(n\).
For even \(n\), if all cycles are positive and some length is
odd, the difference vanishes by \cite[Theorem~4.35]{HR}.
If a negative block occurs, the first block \(B_{0,d}\) is invertible, anticommutes with
\(\Omega\), and commutes with the whole product. Indeed the later
ordinary generators have indices at least \(d+1\), and the later
\(L_j\), \(j>d\), record boxes unchanged by the first block.
It thus identifies the restrictions of the product to the two
eigenspaces, including when the first negative cycle is a singleton.

For a split type, \cite[Theorem~4.35(b)]{HR} gives
\[
 a_\alpha-b_\alpha
     =\pm(q+1)^k\chi_\alpha^A(T_{w_{\mu/2}};q^2).
\]
Here \(\chi_\alpha^A\) is the type \(A\) character of shape
\(\alpha\) evaluated at the minimum word with the halved lengths.
The normalization factor is
\(v^{n-k}(v+v^{-1})^k/v^{n-2k}=(q+1)^k\).
The sign disappears on squaring. Summing the squares of these
differences now gives exactly the correction in \eqref{Dtrace}.
\end{proof}

\keepblock{8\baselineskip}
\begin{example}[The two classes of positive four-cycles in \(D_4\)]
Take \(\mu=(4)\). In the auxiliary algebra the one-diagram terms are
hooks in either color. If both diagrams are nonempty, each is a hook,
and the square of the weight contains \((q-1)^2\). Thus
\[
 \begin{aligned}
 M(q)
 &=2I_4(q^2)+(q-1)^2\sum_{i=1}^3 I_i(q^2)I_{4-i}(q^2)\\
 &=2I_4(q^2)+(q-1)^2(3+4q^2+3q^4).
 \end{aligned}
\]
The correction inside the numerator of \eqref{Dtrace} is
\((q+1)^2(1+q^4)\). Both classes therefore have polynomial
\[
                3-2q+5q^2-4q^3+5q^4-2q^5+3q^6.
\]
The adjective \emph{positive} for the cycle refers to its sign product.
The conjugacy classes themselves fail the coefficient test.
\end{example}

\section{A recursion on occupied sites}\label{shifts}
We now take only negative cycles, with \(\delta=1\) in \(B,C\) and
\(\delta=0\) in \(D\). Write \(d_i=\lambda_{r+1-i}\), in increasing
order with repetitions. In the auxiliary algebra for either value of
\(\delta\) take \(Q_1=q^\delta\), \(Q_2=-1\). By \eqref{Dtrace}, the
sum of squares of the resulting character vector is
\(\kappa_\delta N^\delta_\lambda\).

\subsection{Moving a ribbon}
We use the charge-zero beta sets of \cite[\S2.4]{Fayers}.
Label two copies of \(\ZZ\) by \(X,Y\), with
\(\epsilon_X=\delta,\epsilon_Y=0\) and
\(\sigma_X=1,\sigma_Y=-1\). For a partition \(\rho\) mark the sites
\[
             \rho_i-i,\qquad i=1,2,\ldots
\]
as occupied, taking missing parts to be zero. The empty configuration
occupies all negative integers. These configurations are exactly the
ones obtained from it by moving finitely many particles and preserving
their total number in the changed region. In fact if the occupied
sites in descending order are \(x_i\), then \(x_i=-i\) eventually
and \(x_i+i\) are the parts of a partition. The energy is the number of
boxes. Use the pairs of configurations as an orthonormal basis and
denote the empty pair by \(\vac\). All scalar products of polynomial
vectors below are bilinear.

Write \(e^Z_{yx}\) for the move from \(x\) to \(y\) on copy \(Z\),
allowed only from an occupied site to an empty one. Its sign is
\((-1)^j\) with \(j\) the number of occupied sites strictly between
the two. A forbidden move is zero. Put \(e^Z_{xx}\) equal to the
indicator of occupancy.
By the abacus rule \cite[Lemma~1]{Wildon}, a move from \(x\)
to \(y=x+d\), \(d>0\), adds a ribbon of length \(d\) and height
\(j\), increasing the energy by \(d\). To pass from the finite
abacus to these sites take \(l\) at least the number of rows plus
\(d\), translate the bead positions \(\rho_i+l-i\), \(1\le i\le l\),
by \(-l\), and reverse a removal. A bead finishing in row \(k\)
ends the row at column \(y+k\), so the largest content is \(y\).

The block weights now give a recursion over \(\ZZ[q]\). Start with
coefficient \(1\) on \(\vac\) and zero elsewhere. For
\(d=\lambda_r,\lambda_{r-1},\ldots,\lambda_1\), with \(m\) the sum
already processed, apply
\begin{equation}\label{up}
 R_d(m)=\sum_{Z,x}\sigma_Z q^{m+x+d+\epsilon_Z} e^Z_{x+d,x}.
\end{equation}
Accumulate coefficients at identical configurations. Every step has
finite support and the exponents on allowed moves are nonnegative,
since a diagram of size at most \(m\) has at most \(m\) rows before
the addition. The rule \eqref{negblock} proves that the sum of squares of the
final coefficients is \(\kappa_\delta N^\delta_\lambda\).

\begin{example}\label{ribbondiag}
Consider \((3,1)\) on \(X\) with \(Y\) empty. Moving from \(-3\) to
\(1\) passes one occupied site, namely \(-1\). The new diagram is
\((3,3,2)\). For a block following these four boxes, the factor in
\eqref{up} is \(-q^{5+\delta}\), since the top right box of the new
ribbon has content \(1\).
\begin{center}
\begin{tikzpicture}[font=\small]
 \begin{scope}[x=.48cm,y=-.48cm]
 \foreach \i/\j in {0/0,1/0,2/0,0/1}{
   \draw[ink,fill=ink!10] (\i,\j) rectangle ++(1,1);}
 \foreach \i/\j in {1/1,2/1,0/2,1/2}{
   \draw[accent,fill=accent!23] (\i,\j) rectangle ++(1,1);}
 \node at (2.5,1.5) {\scriptsize \(1\)};
 \node at (1.5,1.5) {\scriptsize \(0\)};
 \node at (1.5,2.5) {\scriptsize \(-1\)};
 \node at (.5,2.5) {\scriptsize \(-2\)};
 \end{scope}
 \begin{scope}[x=.78cm,xshift=5.8cm,yshift=-.97cm]
 \draw[ink!55] (-4.6,0)--(3.6,0);
 \foreach \x in {-4,...,3}{
  \draw[ink,fill=white] (\x,0) circle[radius=2.6pt];
  \node[below=3pt] at (\x,0) {\(\scriptstyle \x\)};}
 \foreach \x in {-4,-1,2}{\fill[ink] (\x,0) circle[radius=2.7pt];}
 \fill[accent] (-3,0) circle[radius=2.7pt];
 \draw[accent,line width=1pt] (1,0) circle[radius=3pt];
 \draw[accent,thick,-{Stealth[length=2mm]}] (-3,.14) to[bend left=27]
 node[above] {\(\scriptstyle d=4\)} (1,.14);
 \node[anchor=east] at (-4.54,.04) {\(\cdots\)};
 \end{scope}
\end{tikzpicture}

{\small The shaded ribbon and the move on the initial occupied set.}
\end{center}
\end{example}

\subsection{A recursion in the number of parts}
Write \(q=v^2\), \([j]_v=v^j-v^{-j}\), and
\(\eta_X=v^\delta,\ \eta_Y=-v^{-\delta}\).
For \(k\in\ZZ\) and \(h\ge1\) define
\[
 A_k(h)=\sum_{Z,x}\eta_Z^h v^{h(2x+k+1)}e^Z_{x+k,x}.
\]
For \(k\ne0\) this sum is finite on each configuration. For \(k=0\)
sum the occupied negative tail geometrically, initially for real
\(v>1\). The resulting formulas are rational identities. Transposition
sends \(A_k(h)\) to \(A_{-k}(h)\), and
\begin{equation}\label{vacrules}
 A_{-k}(h)\vac=0\ (k>0),\qquad A_0(h)\vac=H_h^\delta\vac,\qquad
 H_h^\delta=\frac{v^{\delta h}+(-1)^h v^{-\delta h}}{[h]_v}.
\end{equation}
In fact \(\sum_{x<0}v^{h(2x+1)}=1/[h]_v\).
Use the operators of Okounkov and Pandharipande
\cite[(2.5)--(2.8)]{OP} on each copy of the sites separately.
Their half-integer site is \(x+\tfrac12\), and their index is
the negative of our displacement. Thus
\[
        A_k(h)=\sum_{Z=X,Y}\eta_Z^h
                    \mathcal E^{Z}_{-k}(2h\log v).
\]
For \(k=0\) the correction for normal ordering is precisely the
geometric tail \(1/[h]_v\) on each copy, before multiplication
by \(\eta_Z^h\). The two copies commute. With
\([P,Q]=PQ-QP\), their commutation relation gives
\begin{equation}\label{torus}
 [A_k(h),A_l(j)]=[hl-jk]_v A_{k+l}(h+j).
\end{equation}
Indeed the determinant in \cite[(2.8)]{OP} is
\(2(hl-jk)\log v\). This also covers \(k+l=0\), since the
diagonal operator already includes the vacuum term.

Write \(\av{P}\) for the coefficient of \(\vac\) in \(P\vac\).
Since \(R_d(m)=v^{2m+d-1+\delta} A_d(1)\), the product of the
scalar powers for one sequence of moves is \(v^{L_\delta}\).
Indeed each block contributes \(2m+d-1+\delta\), with \(m\)
the size of the preceding blocks. Taking the bilinear square yields
\begin{equation}\label{expectation}
 \kappa_\delta N^\delta_\lambda(v^2)=v^{2L_\delta}
 \av{A_{-\lambda_r}(1)\cdots A_{-\lambda_1}(1)
       A_{\lambda_1}(1)\cdots A_{\lambda_r}(1)} .
\end{equation}
We adapt the vacuum expectation recursions of
\cite[\S3.1]{Johnson} and \cite[\S4.3]{BSSZ}. Proper sublists
may have total displacement zero, so intermediate diagonal
operators must be retained.
Evaluate the empty word as \(1\). Assign zero to a word beginning with a positive
shift or ending with a negative shift. Remove a zero shift at an end
and multiply by \(H_h^\delta\). Otherwise move the rightmost nonpositive
shift past the next positive shift, adding the commutator
\eqref{torus}. The swapped term decreases the number of nonpositive
letters to the left of positive letters, counted with multiplicity
of pairs. The commutator term decreases the length. This proves
termination. In a surviving term each factor \(H_h^\delta\) consumes a
disjoint set of \(h\) original letters with total shift zero. Each such
set has at least two letters. There are at most \(r\) such factors,
with \(2\le h\le 2r\). The total number of branches is bounded in terms of
\(r\) alone, because words have length at most \(2r\)
and between length decreases there are at most \((2r)^2\) swaps.

\section{An arithmetic test for any number of parts}\label{arithmetic}

For each residue class we will specify a polynomial on each
of finitely many integer intervals. The coefficients of the trace
in that residue class are its values, up to the factor \(\kappa_\delta\).

\begin{enumerate}[label=\textbf{\arabic*.}]
\item Use the letter recursion following \eqref{expectation}
on pairs \((k,h)\), retaining products at the leaves. For odd \(h\)
one has \(H_h^1=1\) and \(H_h^0=0\). Put \(M=4\lcm(1,\ldots,r)\).
For even \(h\) the integer \(2h\) divides \(M\), and we use
\[
 H_h^\delta=-\frac{v^{(1+\delta)h}+v^{(1-\delta)h}}{1-v^M}
            \sum_{i=0}^{M/(2h)-1}v^{2hi}.
\]
In a nonzero product with \(s\) such factors insert
\((1-v^M)^{r-s}\) in the numerator. Include \(v^{2L_\delta}\),
expand the numerators and the brackets \([j]_v\), and sum.
Denote the resulting list by \((\beta,c_\beta)\) for the
nonzero terms \(c_\beta v^\beta\), combining equal exponents.
All these operations precede division by the common denominator.
\item For each even \(b\), \(0\le b<M\), keep the pairs with
\(\beta\equiv b\bmod M\), and put \(t_\beta=(\beta-b)/M\).
Put \(W_b=\lfloor(4L_\delta-b)/M\rfloor\).
Skip the residue if \(W_b<0\). Cut the integer interval \([0,W_b]\)
at each \(t_\beta\) with \(0<t_\beta\le W_b\), starting a new
interval at that point. Terms with \(t_\beta\le0\) contribute on
every interval. For each resulting \([u,w]\) put
\begin{equation}\label{piece}
 P(X)=\sum_{t_\beta\le u}c_\beta
          \binom{X-t_\beta+r-1}{r-1},
 \qquad
 \binom{Y}{j}=\frac{\prod_{i=0}^{j-1}(Y-i)}{j!}.
\end{equation}

\item Require \(P\ge0\) at \(u,w\) and at the floor and ceiling of
each real zero of \(P'\) in \([u,w]\). Skip the derivative check for
a constant polynomial. The partition passes exactly when every
requirement holds.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{main}\textup{(C)}]
The right side of \eqref{expectation} is the list numerator divided by
\((1-v^M)^r\). By multiplying \(r\) geometric series, the coefficient
of \(v^{b+Mx}\) is exactly \eqref{piece} at \(X=x\). This also works
with Laurent numerators. The trace uses \(2L_\delta\) simple multiplications,
each of degree at most one in \(q\), so \(0\le b+Mx\le4L_\delta\) includes
all needed powers. Only even exponents matter since the trace is
a polynomial in \(v^2\). Between consecutive derivative zeros the
polynomial is monotone. Its minimum on the integers of each such
piece is therefore tested at one of the specified points. These
facts prove both directions of the test.

Each numerator factor has a bounded number of terms in terms of \(r\).
Its exponents are affine forms in the parts on each branch of the
letter recursion, whose decisions are signs of linear forms.
Consequently the number of cuts, polynomials and selected evaluations
is bounded solely in terms of \(r\), and their degrees are at most
\(r-1\). This gives the claimed uniform arithmetic criterion.
\end{proof}

\begin{example}[The residue test in rank four]
Take \(\lambda=(2,1,1)\) in \(B_4\). Then \(L_1=10\), \(r=3\) and
\(M=24\). To see the signs using only a few terms of the numerator,
the two singleton steps of \eqref{up} give
\[
 q^4 X_{(2)}+q^2 X_{(1,1)}
      -2q^2 X_{(1)}Y_{(1)}
      +q^2 Y_{(2)}+Y_{(1,1)} ,
\]
where \(X_\alpha Y_\beta\) denotes the configuration \((\alpha,\beta)\)
and an empty factor is omitted. A last move of size two followed by
the sum of squares gives
\[
 1+8q^6-4q^7+8q^8+6q^{10}+8q^{12}-4q^{13}+8q^{14}+q^{20}.
\]
In the progression \(b=14\), multiplication by \((1-v^{24})^3\)
leaves \(c_{14}=-4\) and \(c_{38}=12\) in the required range.
The two pieces of \eqref{piece} give \(-4\) at \(x=0\) and
\(-4\binom32+12\binom22=0\) at \(x=1\).
The progression \(b=2\) detects the second negative coefficient,
at \(x=1\).
\end{example}

\keepblock{12\baselineskip}
\begin{example}[Signed cycles in ranks five and six]
For four parts the types can differ even in the sign test.
Here are three low coefficients of the two pairs of polynomials
obtained by \eqref{up}. The last column gives the value at one.
\[
\begin{array}{ccrrrr}
\toprule
  \lambda&\delta& [q^8]&[q^{10}]&[q^{11}]&N^\delta_\lambda(1)\\
\midrule
(3,1,1,1)&1& 16&0&0&288\\
         &0& 15&-6&0&144\\
(2,2,1,1)&1&6&8&-8&256\\
         &0&2&16&0&128\\
\bottomrule
\end{array}
\]
Put \(t=q^2\). For the first and last rows the polynomials are
\[
 \begin{aligned}
 N^1_{(3,1,1,1)}(q)&=1+t^{18}+16(t^4+t^{14})+34(t^6+t^{12})\\
 &\quad +8(t^7+t^{11})+69(t^8+t^{10})+32t^9,\\
 N^0_{(2,2,1,1)}(q)&=1+t^{16}+4(t^3+t^{13})+2(t^4+t^{12})\\
 &\quad+16(t^5+t^{11})+8(t^6+t^{10})+12(t^7+t^9)+42t^8.
 \end{aligned}
\]
In each type exactly one of the displayed partitions is positive.

The first row also clarifies the cyclotomic notation for two small
ranks. Its rank-five counterpart satisfies, by \eqref{up},
\[
 N^1_{(3,1,1)}(q)=1+7(t^3+t^8)+8(t^4+t^5+t^6+t^7)+t^{11}.
\]
A negative cycle of length \(d\) contributes \(X^d+1\) to the
characteristic polynomial. Hence for \(n=5,6\) the positive class
\((3,1^{n-3})\) has polynomial
\[
 (X^3+1)(X+1)^{n-3}=\Phi_6(X)\Phi_2(X)^{n-2}.
\]
The second \(B_5\) entry and the last \(B_6\) entry in
\cite[\S4, p.~282]{positive} have exponents \(2,3\) on \(\Phi_2\),
respectively. Both printed products have degree \(n-1\). The cycle
description gives exponents \(3,4\), respectively.
\end{example}

\section{The first negative coefficient in the classical types}\label{mixed}
We locate the first negative coefficient by expanding the characters
at \(q=0\). Multiply their vector by \((-1)^{\ell(w)}\), which
leaves its squared norm unchanged. By \eqref{posblock} the normalized
weight of a positive block is \((-q)^{h_D}(1-q)^{p-1}\) for an
addition \(D\) containing no \(2\)-by-\(2\) square, and zero otherwise.
Thus its constant matrix is entrywise nonnegative and its linear
matrix is entrywise nonpositive. At degree zero the permitted
additions are exactly vertical strips, meaning at most one box per row
in each diagram. In particular, one may always append a column below
the existing first column. We first treat the case of positive
fixed points following nonempty negative blocks, including the
low-degree calculation needed for the other case.

\subsection{Adding positive fixed points in type B}

In the space of Section~\ref{charconv} write \(X_\alpha Y_\beta\)
for the basis vector of a pair of diagrams, suppressing empty factors.
Set \(x_j=X_{(1^j)}\), \(y_j=Y_{(1^j)}\), so \(x_0=y_0=1\).
Each positive singleton acts by the operator \(U\) of that section.

Consider negative cycles of lengths
\[
   d_1\le\cdots\le d_r,\qquad
   r\ge 1,\qquad m=\sum_{i=1}^r d_i.
\]
Start at the empty pair of diagrams with coefficient \(1\). At step \(i\),
put \(M=\sum_{j<i}d_j\) and attach a ribbon \(R\) of \(d_i\) boxes in
one component \(Z\in\{X,Y\}\). Write \(\epsilon=1\) for \(Z=X\) and
\(\epsilon=0\) for \(Z=Y\).  With rows and columns numbered from \(1\),
let \(c_{\max}(R)\) be the greatest column index minus row index of a box
of \(R\), and let \(\operatorname{ht}(R)\) be its number of occupied rows minus one.
The sign-normalized ribbon weight is
\begin{equation}\label{mixed1}
  (-1)^{d_i-1-\operatorname{ht}(R)+\epsilon}\,q^{M+c_{\max}(R)+\epsilon}.
\end{equation}
Indeed by \eqref{negblock} the unnormalized weight is
\((-1)^{\operatorname{ht}(R)}q^{M+c_{\max}(R)}\) times \(q\) or \(-1\) according as the
component is \(X\) or \(Y\). Multiplication by \((-1)^{d_i}\)
gives \eqref{mixed1}.  Let \(F(q)\) be the resulting sum of weighted paths.
In the ribbon formula for the trace vector, adjoining \(b\) positive
one-cycles replaces \(F(q)\) by \(U^b F(q)\). The overall sign has
no effect on the squared norm.

\keepblock{6\baselineskip}
\begin{lemma}\label{Bsingle}
For every integer \(b\ge 1\),
\begin{equation}\label{mixed2}
    [q^r]\,\langle U^b F(q),U^b F(q)\rangle <0 .
\end{equation}
The pairing is extended bilinearly over the polynomial ring.
\end{lemma}
\begin{proof}
Call the exponent of \(q\) in a step its cost. If the old diagram in the
chosen component has \(t\) rows, the highest
row touched by \(R\) has index at most \(t+1\). Hence
\(c_{\max}(R)\ge -t\), with equality precisely when the entire addition is a
vertical extension of the first column below the old diagram.
Indeed equality forces the highest new box to be in column \(1\) and
row \(t+1\), and all lower rows then have length at most \(1\).
Thus every exponent in \eqref{mixed1} is nonnegative, and only pure
\(Y\)-columns (including the initial empty state)
can persist at cost zero.  Once a path leaves a pure \(Y\)-column it can
never return to one, since diagrams only grow.

Suppose that the first departure occurs at step \(i\). Up to this point
the state is \(y_M\). An addition to \(X\) has cost at least \(M+1\),
with equality precisely for a single column. An addition to \(Y\)
causing departure includes the box in row \(1\), column \(2\), so again
the cost is at least \(M+1\), with equality precisely when the resulting
diagram has width \(2\). In either case \(M+1\ge i\). Every later step
costs at least \(1\). Consequently, for \(A=[q^r]F(q)\),
\begin{equation}\label{mixed3}
    F(q)=y_m+q^r A\pmod {q^{r+1}} .
\end{equation}
To contribute to \(A\), a path must have \(d_1=\cdots=d_{i-1}=1\),
make its departure at the minimum cost \(i\), and subsequently pay
exactly \(1\) at every step.

We now enumerate these paths. After departure, a cost-one step in
\(X\) is possible only from a pure \(X\)-column and extends that column.
A cost-one step in \(Y\) is possible only when the old \(Y\)-diagram
has exactly \(M-1\) rows for the then current total size \(M\), and
extends its first column vertically. These assertions follow from
\(M+c_{\max}(R)+\epsilon\ge M-t+\epsilon\) and its equality condition above.

If \(m=1\), then \(F(q)=y_1-qx_1\). For the rest of the enumeration let
\(m\ge2\), write \(s=\#\{j:d_j=1\}\), and put
\(H_m=Y_{(2,1^{m-2})}\). We obtain
\begin{equation}\label{mixed4}
   A=(-1)^r x_m-s x_1y_{m-1}+(s-1)H_m + R_0 .
\end{equation}
Here \(R_0=0\) unless \(r\ge2\) and
\((d_1,\ldots,d_r)=(1,\ldots,1,d)\) with \(d>1\). In this exceptional
case
\begin{equation}\label{mixed5}
 R_0=-x_d y_{r-1}+
 \begin{cases}
    Y_{(2^d,1^{r-1-d})},&d<r,\\
    0,&d=r,\\
    -Y_{(2^r,1^{d-r-1})},&d>r .
 \end{cases}
\end{equation}
For clarity, the enumeration proving \eqref{mixed4}--\eqref{mixed5} is as follows.
\begin{itemize}
\item If every step is taken in \(X\), all additions are vertical
and each has sign \(-1\), giving the first term. To keep exactly one
box in \(X\), choose one of the \(s\) singletons to be added there
and make all other additions vertical in \(Y\), giving the second
term. If the path starts in \(X\) then changes to \(Y\), it must
change immediately after the first singleton, since a cost-one
extension in \(Y\) requires exactly one box outside its first column.
\item For departure in \(Y\) at step \(i=1\) with \(d_1>1\), the
only width-two ribbon from the empty diagram is \((2,1^{d_1-2})\).
Its sign is \(-1\). All subsequent additions are vertical in \(Y\).
If \(s>0\), departure by placing a singleton in the second column
can occur at any step \(2,\ldots,s\), always with sign \(+1\).
All subsequent additions are vertical in \(Y\). These contributions
give the coefficient \(s-1\).
\item The only remaining possibility is departure after a nonempty
prefix of singletons by a block of size \(d>1\). If it is placed in
\(X\), the resulting state has boxes in both components and at least
two in \(X\). If it is placed in \(Y\), a connected width-two
addition includes at least two boxes in the second column, since
the left neighbor of its top box is already occupied. Neither state
admits another cost-one step. Thus the departure must be the last
step. The \(X\)-choice gives \(-x_d y_{r-1}\). For the \(Y\)-choice,
the old diagram is a column of height \(r-1\). Either the added boxes
all lie in the second column, requiring \(d\le r-1\), or the ribbon
crosses from column \(2\) to column \(1\) in row \(r\), requiring
\(d\ge r+1\). In the latter case column \(2\) must end in row \(r\)
to avoid a square. The two possible heights of the ribbon are
\(d-1\) and \(d-2\), giving the signs in \eqref{mixed5}.
\end{itemize}

For \(1\le k\le m\) put \(a_k=\langle D^k A,y_{m-k}\rangle\).  We claim
that \(a_k<0\). This holds for \(m=1\) by the explicit formula. For
\(m\ge2\), removing \(k\) boxes from \(x_1 y_{m-1}\) to reach \(y_{m-k}\)
can be done in \(k\) ways, according to the position of the \(X\)-removal.
For \(H_m\) the same count holds except when \(k=m\), in which case
the second-column box must be removed before the top-left box,
giving \(m-1\) ways. The term \(x_m\) contributes only when \(k=m\).
Hence the contribution from the first three terms in \eqref{mixed4} equals
\[
    -k+\big((-1)^r-s+1\big)\mathbf1_{k=m}.
\]
This is strictly negative. For \(k=m\ge3\) the correction is at most
\(2\). For \(k=m=2\) either \(r=1\) or \(s=2\).
In \eqref{mixed5} the negative term contributes \(-\binom{k}{d}\), interpreted
as zero for \(k<d\). The only possible positive term requires \(d<r\)
and contributes at most \(\binom{k}{d}\), because the positions of
the \(d\) removals from column \(2\) determine the whole removal
sequence. Thus the exceptional contribution is nonpositive, proving
the claim.

The relation \(DU-UD=2I\) from Section~\ref{charconv} gives
\[
  D^b U^b=
  \sum_{k=0}^b \binom{b}{k}^{\!2}(b-k)!\,2^{b-k} U^k D^k .
\]
Indeed \(DU^v=U^vD+2vU^{v-1}\), and induction on \(u\) gives the
coefficient \(\binom{u}{j}\binom{v}{j}j!\,2^j\) of
\(U^{v-j}D^{u-j}\) in \(D^u U^v\).  Since \(\langle A,y_m\rangle=0\)
and \(D^k y_m=y_{m-k}\) for \(k\le m\), \eqref{mixed3} yields
\[
  [q^r]\,\langle U^b F(q),U^b F(q)\rangle
   =2\sum_{k=1}^{\min(b,m)}
       \binom{b}{k}^{\!2}(b-k)!\,2^{b-k} a_k<0 .
\]
This proves \eqref{mixed2}, and \eqref{mixed3} also shows that every intervening
coefficient of degree \(1,\ldots,r-1\) vanishes.
\end{proof}

\keepblock{9\baselineskip}
\subsection{Negative blocks in the auxiliary algebra}\label{negprefix}
For type \(D\) we need the leading part of the auxiliary vector. Keep
the notation \(x_j,y_j,U\) of the preceding argument. Let
\(d_1\le\cdots\le d_r\) be negative cycle lengths, where \(r\ge2\)
is even, and put \(m=\sum d_i\). The negative prefix can have size
\(m=2\) or \(3\) even though the ambient group has rank at least four.
Take \(Q_1=1\), and normalize the trace vector of this prefix by
\((-1)^{m-r}\). Denote it by \(F^0(q)\). At a step with preceding
size \(b\), a ribbon \(R\) in color \(Z\) has signed weight
\[
 u_Z(-1)^{|R|-1-\operatorname{ht}(R)}q^{b+c_{\max}(R)},\qquad
 u_X=1,\quad u_Y=-1,
\]
where \(c_{\max}\) is the largest box content.

\keepblock{10\baselineskip}
\begin{lemma}\label{Dlead}
We have
\[
 F^0(q)=x_m+y_m-q^p G+O(q^{p+1}),\qquad
 p=\begin{cases}r-1&d_1=1,\\r&d_1>1.\end{cases}
\]
Here \(G\) is a nonnegative integral combination of bipartitions.
If \(d_1=1\) it contains \(x_1y_{m-1}\). If \(d_1>1\) it contains
\(X_{(2,1^{m-2})}\).
\end{lemma}

\begin{proof}
The bound \(c_{\max}(R)\ge-t\) for a diagram with \(t\) rows shows
that a zero-cost path stays a pure column in one color. Both such
paths give positive sign because \(r\) is even. Consider the first
departure at step \(i\). Adding a second column costs at least \(b+1\)
because of the new box \((1,2)\). Entering the other diagram costs
at least \(b\), with equality only for a column. Every subsequent
step costs at least one. If both diagrams contain at least two boxes,
every subsequent step costs at least two.

Suppose \(d_1=1\). A second column costs at least \(i\) at departure,
hence at least \(r\) in total. A color change costs at least \(i-1\),
hence at least \(r-1\) in total. To achieve \(r-1\) all preceding
blocks must be singletons, the new block must form a column, and every
later step must cost one. If the change is last, the two colors have
\(r-1\) and one blocks. Otherwise each later step extends one column
vertically while the other has just one box. One color therefore has
a single singleton block, and the other has \(r-1\) blocks. In either
case both block counts are odd and the sign is negative. Taking the
first singleton in \(X\) and every other block in \(Y\) realizes the
required pair. This argument counts each path once even for two
singletons.

Suppose \(d_1>1\). Creating a second column costs, with the remaining
steps, at least \(2(i-1)+1+(r-i)=r+i-1\). Equality with \(r\)
requires \(i=1\) and a width-two hook \((2,1^{d_1-2})\).
All later steps extend its first column vertically at cost one.
The extra horizontal edge gives negative sign, in either color.
Changing color first at \(i\ge2\) costs in total at least
\(2(i-1)+2(r-i)=2r-2\). Equality with \(r\) requires \(r=2\),
\(d_1=2\), and an entire column in each color, again of negative
sign. Taking the hook in \(X\) proves the remaining assertion.
\end{proof}

If the only positive cycles are \(b\ge1\) singletons, the trace is
\(\frac12\langle U^bF^0,U^bF^0\rangle\) by \eqref{Dtrace}. Its
coefficient in degree \(p\) is
\[
          -\langle U^b(x_m+y_m),U^bG\rangle<0.
\]
Indeed, \(y_m\) and \(x_1y_{m-1}\) have the common successor
\(x_1y_m\), while \(x_m\) and \(X_{(2,1^{m-2})}\) have
\(X_{(2,1^{m-1})}\). Continue from that successor with any common
sequence of \(b-1\) additions. All intermediate degrees between zero
and \(p\) vanish.

\keepblock{12\baselineskip}
\begin{example}
In \(B_2\) a negative and a positive singleton give
\(F=y_1-qx_1\), with one common successor of the two shapes.
The polynomial is \(3-2q+3q^2\). For two negative singletons in
the auxiliary algebra,
\(F^0=x_2+y_2-2qx_1y_1+q^2(X_{(2)}+Y_{(2)})\).
Adjoining two positive singletons gives a class in \(D_4\).
Here \(D^2 U^2=U^2D^2+8UD+8I\), where \(D\) denotes box removal.
The coefficient of \(q\) in the type \(D\) trace is
\(-2\langle U^2(x_2+y_2),U^2 x_1y_1\rangle=-40\).
The squared norms of \(F^0,DF^0,D^2F^0\)
are respectively
\[
    2(1+q^2)^2,\qquad 2(1-q)^4,\qquad 4(1-q)^4 .
\]
Hence \(\tfrac12\langle U^2F^0,U^2F^0\rangle
=18-40q+76q^2-40q^3+18q^4\).
\end{example}

\subsection{Positive cycles of length at least two}

In type \(B\), the normalized vector from the negative blocks has
nonnegative constant term and nonpositive linear term, entry by
entry. For two or more blocks this follows from \eqref{mixed3}. For one block
it follows from \eqref{mixed4} with \(s=0\) if \(m>1\), or directly for \(m=1\).
With no negative blocks use the empty configuration of weight \(1\).
The signs of the constant and linear terms persist through all the
positive blocks, by the multiplication rule above.

If a positive block has size \(d\ge2\), put it last. Before it,
there is a state with positive constant term, for instance the one
obtained by extending only the first column in \(Y\). Extend one
column in \(X\) by one box and the first column in \(Y\) by \(d-1\)
boxes. This last addition has at least two components and no horizontal
edges. Its weight has positive constant and strictly negative linear
term. Thus some state has both those properties, so the coefficient
of \(q\) in the squared norm is strictly negative. Type \(B\) is
settled, since the only remaining nonelliptic nonidentity case has
negative cycles together with positive fixed points, covered by \eqref{mixed2}.

For type \(A_{n-1}\) one can read the coefficient directly from
\eqref{bitraceA}. Every row has positive sum, so \(s(M)\ge k\), and
\[
            [q]N^A_\mu=-2\sum_{M\in\mathcal M_\mu}(s(M)-k).
\]
If \(k\ge2\) and \(\mu_i\ge2\), choose \(j\ne i\).
Starting with \(\operatorname{diag}(\mu)\), subtract one from
each of \(m_{ii},m_{jj}\) and add one to each of \(m_{ij},m_{ji}\).
The margins are unchanged and the support has grown by at least
one. This proves strict negativity. For \(k=1\) the single matrix
gives \(I_n(q^2)\), and the identity class has constant trace.

In type \(D\), assume again that some positive cycle has length
at least two. If a negative cycle also occurs, Lemma~\ref{Dlead}
gives the required signs for the normalized negative prefix.
The same disconnected last addition gives \([q]M<0\), hence
\([q]N_C<0\) by \eqref{Dtrace}.
When all cycles are positive and some length is odd, we again have
\(N_C=M/2\), and the argument starts with the empty pair.

It remains to consider the split case of \(k\) positive cycles, all
of even length. We compare the two terms in \eqref{Dtrace} in degree
one. Denote by \(a_\rho\) and \(-b_\rho\) the constant and linear
coefficients of the normalized auxiliary vector at a pair \(\rho\).
Both \(a_\rho,b_\rho\) are nonnegative. For a partition \(\alpha\)
of \(n/2\), let \(c_\alpha\) count the chains of vertical strips of
successive sizes \(\mu_i/2\) ending at \(\alpha\). Thus
\(N^A_{\mu/2}(0)=\sum_\alpha c_\alpha^2\).
Duplicate each such chain in the two diagrams. At each step the
added skew pair has at least two connected components, so the
negative of the linear coefficient of its weight is at least one.
The duplicated chains therefore give
\[
 a_{(\alpha,\alpha)}\ge c_\alpha,\qquad
 b_{(\alpha,\alpha)}\ge k c_\alpha .
\]
Moreover \(x_1y_{n-1}\) has strictly positive \(a_\rho,b_\rho\).
Place one box in \(X\) and the other \(\mu_1-1\) in a column in \(Y\)
at the first step, then extend the \(Y\)-column at every step.
The two shapes are unequal since \(n\ge4\). Consequently
\[
 -\tfrac12[q]M=\sum_\rho a_\rho b_\rho>
       k\sum_\alpha c_\alpha^2
       =\tfrac12[q]\bigl((q+1)^{2k}N^A_{\mu/2}(q^2)\bigr).
\]
This gives \([q]N_C<0\) even after the correction. The proof of
Theorem~\ref{main} for the classical types is now complete.

\section{A spectral formula and parabolic supports}\label{parabolic}

We now express the trace in the ordinary group algebra. This will
locate negative coefficients for classes whose natural representatives
belong to proper parabolics. The resulting argument for the exceptional
types uses the ordinary elliptic class data of Section~\ref{foundations}.

\subsection{An operator on the group algebra}
For any \(w\in W\), let \(t_a\) be the angle fraction of a root line
as in Section~\ref{angleprep}, with \(s_a\) its reflection. For a
parabolic subgroup \(K\) put
\[
 D_K=\sum_{a\text{ in }K}(1-s_a),\qquad
 B=B(w)=\sum_{a\text{ in }W} t_a(1-s_a)\quad\text{in }\mathbb C[W],
\]
where a line is in \(K\) if \(s_a\in K\). These are the unweighted
and weighted group algebra Laplacians of Chapuy and Douvropoulos
\cite[Definition~3.12]{CD}. After conjugating into good position,
reverse the chain of \(K_i\)'s in Section~\ref{angleprep} and refine
it to a maximal chain of standard parabolics. Assign the same weight
\(t_i\) to all steps between \(K_i\) and \(K_{i-1}\).
This gives their parabolic tower construction \cite[(21)]{CD}.
In any unitary representation
\(B\) is positive semidefinite since \(1-s_a\) is twice an orthogonal
projection. It commutes with \(w\), which permutes the lines preserving
\(t_a\). For real \(q>0\) let \(q^B\) act by \(q^\lambda\) on the
\(\lambda\)-eigenspace. Write \(B_l,B_r\) for left and right multiplication
on \(\mathbb C[W]\), and \(\operatorname{Ad}(w)\) for \(x\mapsto wxw^{-1}\).

Geck and Michel \cite[Lemma~4.1, Corollary~4.2 and
Proposition~4.4]{GM} determine the exponents governing the
absolute values of the Hecke eigenvalues for good elements.
To recover a trace one needs the sum of the accompanying roots
of unity at each exponent \cite[\S\S4.5, 5.1]{GM}.
Write \(\Delta\) for the braid lift of the longest element.
A braid is periodic if a positive power of it equals a power of the
full twist \(\Delta^2\). Brou\'e and Michel
\cite[Corollary~4.20]{BM} treat roots of the full twist, and
Trinh \cite[Corollary~9.2.2]{Trinh} gives the character formula
for periodic braids. For a regular elliptic class Lusztig
\cite[\S3(e)--(g)]{positive} computes the trace on shortest
representatives. The formula of Kamgarpour and Whitbread
\cite[\S3.1 and Lemma~8]{KW} assumes a Springer representative.
For an element of order \(d\) this requires an eigenvector for
\(e^{2\pi i/d}\) whose real part lies in the fundamental chamber.

We use the rigidity of finite-order eigenvalues as in \cite{Trinh}.
For a nested chain of parabolic powers, taking a derivative at
\(q=1\) separates the exponents. The corresponding eigenspaces in
the group algebra give the sum of the roots of unity at each exponent.

\keepblock{9\baselineskip}
\begin{theorem}\label{ordtrace}
For any \(w\in C\), including a representative of nonminimal length,
\begin{equation}\label{ordinary.power}
 N_C(q)=\Tr\bigl(\operatorname{Ad}(w)q^{B_l+B_r}\mid\mathbb C[W]\bigr).
\end{equation}
In particular, the coefficient in degree \(j\) is the trace of
\(\operatorname{Ad}(w)\) on the \(j\)-eigenspace of \(B_l+B_r\).
\end{theorem}

The freedom to choose \(w\) applies to the group algebra on the
right. The Hecke trace defining \(N_C\) still uses a shortest
representative.

\begin{proof}
Simultaneous conjugation leaves the right side unchanged. We may therefore
choose a shortest \(w\) in good position in \eqref{goodpower}. Write
\(S_x=(-1)^{\ell(x)}T_x\). The assignment \(s\mapsto S_s\) satisfies
the braid relations, and \(S_s^2-1=(q-1)(1-S_s)\). Thus
\[
 S_w^d=\prod_{i=1}^b (S_{u_{i-1}}^2)^{d(t_i-t_{i-1})},
 \qquad B=\sum_{i=1}^b(t_i-t_{i-1})D_{K_{i-1}}.
\]
Here \(d=\operatorname{ord}(w)\). The squares in the product commute.
Indeed the longest element of each \(K_i\) conjugates its simple
generators among themselves. Shortening by one on opposite sides
gives the corresponding relation for its Hecke element, so its square
is central in that parabolic algebra. The \(K_i\) are nested.
Reversal therefore gives \(S_{w^{-1}}^d=S_w^d\).

On the regular module give the standard basis squared norms
\(q^{\ell(x)}\) and make it orthogonal. Both left and right generators
are self-adjoint by the multiplication rule, hence so are the actions
of \(S_{u_i}\) since \(u_i^{-1}=u_i\). The squares are positive definite.
On restriction to a parabolic, invariant orthogonal complements give
complete reducibility. On a simple summand of dimension \(a\) for the \(K_i\)-algebra
the square acts by \(q^{2c/a}\), as in \cite[Lemma~4.1]{GM}.
Indeed its determinant is \(q^{2c}\), where \(c\) sums the
multiplicities of \(-q\) for the signed generators in a reduced
word for \(u_i\). Positive definiteness selects the positive root. There are only finitely many
possible exponents, independent of the positive value of \(q\).

Identify the moving algebra with \(\mathbb C[W]\) by its signed basis
\(S_x\leftrightarrow x\). In this basis at \(q=1\) the left and right
actions of \(S_y\) are multiplication by \(y\). In either action
\begin{equation}\label{derivative}
 \left.\frac{S_{u_i}^2-1}{q-1}\right|_{q=1}=D_{K_i}.
\end{equation}
Indeed, write the second copy of a reduced word in reverse order
and telescope from the middle with the quadratic relation for \(S_s\).
At \(1\) the conjugated simple reflections pass through the full
inversion sequence of \(u_i\), one per line of \(K_i\).

Let \(X(q)\) send \(h\) to \(S_whS_{w^{-1}}\). Its trace is \(N_C(q)\).
All the left and right square factors for \(X(q)^d\) commute. Thus
\[
 Y(q)=\frac{X(q)^d-I}{d(q-1)}
 \quad\text{extends at }q=1\text{ to } B_l+B_r.
\]
Its eigenvalues belong to the finite list
\(y_\lambda(q)=(q^{d\lambda}-1)/(d(q-1))\) for rational
\(\lambda\), with \(y_\lambda(1)=\lambda\). Let \(\Lambda\) be the finite set of candidate exponents.
The annihilating identity
\(\prod_{\lambda\in\Lambda}(Y(q)-y_\lambda(q)I)=0\)
extends from \(q\ne1\) to \(q=1\) by continuity.
Distinct members never meet on \(q>0\). For \(q\ne1\) the matrix is diagonalizable by the
commuting positive square factors, and at \(1\) by self-adjointness.
The projections
\[
 \Pi_\lambda(q)=
 \prod_{\mu\ne\lambda}
 \frac{Y(q)-y_\mu(q)I}{y_\lambda(q)-y_\mu(q)}
\]
are continuous, including zero projections for absent eigenvalues.
They commute with \(X(q)\). On their respective ranges
\(q^{-\lambda}X(q)\) has \(d\)-th power \(I\). Consequently
\(q^{-\lambda}\Tr(X(q)\Pi_\lambda(q))\) is continuous with values in
a finite set of sums of \(d\)-th roots of unity. It equals its value
at \(1\). Summing over \(\lambda\) proves the identity.
Uniqueness of the expansion follows by clearing denominators of the
exponents and comparing ordinary polynomials.
\end{proof}

\begin{example}[A reflection in type \(A_2\)]
Let \(w=s\) be a simple transposition in \(\mathfrak S_3\). Only its
own line has nonzero fraction, so \(B=(1-s)/2\). On the two fixed
labels \(1,s\) the eigenvalues of \(B_l+B_r\) are \(0,2\), with
conjugation acting trivially. The remaining four labels form a free
orbit for left and right multiplication by \(s\). Their four sign
choices contribute \(1,-q,-q,q^2\), respectively. This recovers
\(2-2q+2q^2\). For the flag interpretation of the same negative
coefficient see \cite[Section~4]{Z3}.
\end{example}

\subsection{The first coefficients on a proper support}
We call \(G=W_J\) a support for a class if the class meets \(G\)
in an element elliptic on \(V_J\). This is the untwisted
parabolic parametrization of \cite[\S1.5.2, Proposition~1.10]{He}.
See also \cite[Theorem~3.2.11]{GP} for nonfusion of elliptic
classes.

Let \(w\ne1\) be nonelliptic. Choose a generic vector in \(V^w\),
so that the only mirrors containing it are those containing all of
\(V^w\). Conjugate the vector into the closed fundamental chamber
and conjugate \(w\) accordingly. Let \(J\) consist of the walls on
which the vector lies. The stabilizer calculation in
Section~\ref{chamberfacts} gives \(w\in W_J\), with
\(\varnothing\ne J\subsetneq S\). The fixed space \(V^w\) is
exactly the orthogonal complement of the span \(V_J\) of the
simple roots of \(J\). One inclusion follows from \(w\in W_J\) and
the other from genericity. Consequently \(w\) is elliptic on \(V_J\).

We may take any least-length element of its \(W_J\)-class.
It is already minimal in the ambient class. Indeed for any chamber
\(C\), the mirrors of the subsystem separating \(C,wC\) alone give
at least the minimum \(W_J\)-displacement. To see this, take the chamber for the
subsystem containing \(C\) and its image under \(w\). Conversely
parabolic length is ambient length on \(W_J\). This proves the
assertion by the chamber formula. For disconnected \(J\), \(w\) is
elliptic in each component, and the parabolic algebra is the tensor
product of the component algebras by the standard basis.

Fix such \(G\) and \(w\in C\cap G\), elliptic on \(V_J\). The lines
outside \(G\) are detected at angle zero, since \(V^w=V_J^\perp\).
Thus \(B\in\mathbb C[G]\) is the operator formed for the elliptic
element in \(G\) itself. All the weights on its root lines are
positive. In any unitary \(G\)-module its kernel is precisely the
invariant space, by summing weighted squared norms of projections.

For each simple complex \(G\)-module \(E\) put
\(f_E(q)=\Tr(wq^B\mid E)\). This is a sum of rational powers with
\(f_{\mathbf1}=1\) on the trivial module. Indeed, the commuting
\(D_{K_i}\) for the nested subgroups have rational eigenvalues.
On a simple \(K_i\)-summand the scalar is an integer trace divided
by its dimension, since each reflection has eigenvalues in
\(\{1,-1\}\). The weights \(t_i-t_{i-1}\) are rational as well. For the
integrality of the corresponding differences of reflection sums
along a maximal chain see \cite[Proposition~3.5]{CD}. Set
\[
 P=\mathbb C[W/G],\qquad A_\lambda=\Tr(w\mid P_\lambda),
\]
where subscripts denote eigenspaces of \(B\). We set
\([q^\lambda]N_C=0\) for nonintegral \(\lambda\).

\keepblock{10\baselineskip}
\begin{lemma}[Comparison on cosets]\label{comparison}
Suppose \(z>0\) and \(f_E(q)=O(q^z)\) as \(q\downarrow0\) for each
nontrivial simple \(G\)-module. Then
\begin{equation}\label{ordinary.coefficient}
 [q^\lambda]N_C=2A_\lambda \qquad(0<\lambda<2z).
\end{equation}
If \(\Tr(w\mid E_z)=0\) for every simple \(E\), the same assertion
holds at \(2z\).
\end{lemma}
\begin{proof}
Act by \(G\times G\) on \(\mathbb C[W]\) by
\((g,h)x=gxh^{-1}\). In \eqref{ordinary.power}, a constituent
\(E\boxtimes F\) contributes \(f_E f_F\), since the reflections
on the right are involutions. Here \(\boxtimes\) denotes the tensor
product with separate actions. Terms with two nontrivial factors
start at degree at least \(2z\), and at higher degree under the
additional hypothesis. The right invariants identify with \(P\)
by summing over each coset. Inversion identifies the left invariants
with the same module for the other action. Their intersection adds
only a constant. This proves both assertions.
\end{proof}

For any \(G\)-module \(M\), the multiplicity pairing with \(P\) is
\begin{equation}\label{detector}
 \dim\operatorname{Hom}_G(P,M)=
 \sum_{\mathcal O}\dim M^{K_{\mathcal O}},
\end{equation}
where \(\mathcal O\) runs over the \(G\)-orbits in \(W/G\) and
\(K_{\mathcal O}\) is a point stabilizer. This follows from the
permutation module formula in Section~\ref{charconv}. In particular,
if the contribution in degree \(p\) in the list of \(f_E\)'s is
minus the multiplicity vector of \(M\), that orbit contributes
\(-\dim M^{K_{\mathcal O}}\) to \(A_p\). This coefficient can vanish.

\subsection{Using the classical character rules on a support}
We next relate \(f_E\) for a component of type \(A\) or \(D\) to our
tableau calculations. Write \(\varepsilon\) for its sign character.

\begin{lemma}\label{fchar}
In type \(A\) or \(D\), let \(E_q\) denote the tableau deformation
of the ordinary simple module \(E\), with the two eigenspaces of the
interchange distinguished for equal diagrams. For \(w\) of minimum
length in its class,
\[
            f_E(q)=(-1)^{\ell(w)}
                    \Tr(T_w\mid(\varepsilon\otimes E)_q).
\]
\end{lemma}
\begin{proof}
The symmetric matrices and the fixed splitting in
Section~\ref{charconv} give continuous simple modules for all
\(q>0\). The signed generators on \((\varepsilon\otimes E)_q\)
are self-adjoint, and at \(1\)
they act as the ordinary generators on \(E\), up to a fixed change
of basis. Take \(w\) in good position. Apply the argument for
\eqref{ordinary.power} to the action \(X(q)=S_w\) on this module,
using just the left factors. In \eqref{derivative} the division by
\(q-1\) was carried out in the algebra before taking the representation,
so continuity at \(1\) suffices. The limit of \(Y(q)\) is now \(B\)
on \(E\). Interpolation of the spectral projections gives the formula for
all \(q>0\). The left side is conjugacy invariant, and the right
side is unchanged among minimum representatives by
\cite[Theorem~3.1(2)]{HN}.
\end{proof}

An elliptic element of \(A_{m-1}\) is a single cycle. For \(D_m\)
take the negative lengths of Lemma~\ref{Dlead}. Denote its reflection
representation by \(V\), and let \(V_0\) be the zero-sum subspace of
the permutation module on \(m\) letters, forgetting any coordinate
signs. For the following formulas we write \([E]\) for a basis
symbol in the representation ring, with sums of representations
interpreted additively.
\begin{proposition}\label{signs}
For these elliptic elements,
\[
 \sum_E f_E(q)[E]=[\mathbf1]-q^p[M]+O(q^{p+1})
\]
with \(M\) an actual representation. In type \(A\), \(p=1\)
and \(M=V_0\). In type \(D\), \(p\) is as in Lemma~\ref{Dlead},
and \(M\) contains \(V\) for \(d_1=1\) and \(V_0\) for \(d_1>1\).
\end{proposition}
\begin{proof}
By Lemma~\ref{fchar}, the vectors of signed Hecke traces used in
Section~\ref{mixed} must be tensored with \(\varepsilon\) to give
the stated list. In \(A_{m-1}\), the single-cycle hooks give the
column with coefficient \(1\) and \((2,1^{m-2})\) with coefficient
\(-q\) up to degree one. When \(m=2\) the latter is the trivial
representation before the twist.

For \(D_m\), take the ordinary restriction of \(F^0\) and divide by
two. This gives the signed trace vector on \(D_m\) before the twist.
Indeed the two orders of an unequal pair give identical traces on
restriction. For equal diagrams the invertible first negative block
interchanges the two eigenspaces of the tableau swap and commutes
with the product, as in the proof of Theorem~\ref{Dformula}. Thus each split trace is half
the unsplit one. The two columns both restrict to sign. By
Lemma~\ref{Dlead} the coefficient in degree \(p\) is a nonpositive
combination of simple modules. Its multiplicities are integers
because the two orders of each unequal pair occur with equal
coefficients, and for an equal pair the two colors can be exchanged
on paths without fixed points and with unchanged weight
(\(r\) is even).

At \(q=1\), the ordinary bipartition module \(x_{m-1}y_1\)
is induced from the stabilizer of a singleton
\cite[Appendix~A.2]{CS}. A basis is indexed by the singleton
\(j\). A permutation \(\pi\) sends the \(j\)-th basis vector to
the \(\pi(j)\)-th times \(\operatorname{sgn}(\pi)\), and a coordinate sign
change negates just its own basis vector. Indeed the inducing
character is the permutation sign on the other \(m-1\) positions
times the coordinate sign at the singleton. On \(D_m\) this is
\(\varepsilon\otimes V\).

The pure hook \(X_{(2,1^{m-2})}\) factors through the symmetric
group. By the hook description in \cite[\S1]{Marin} it affords
\(\bigwedge^{m-2}V_0\cong(\det V_0)\otimes V_0^*\).
This is \(\varepsilon\otimes V_0\) in type \(A\) and also on
restriction to \(D_m\), since an even number of coordinate sign
changes leaves the determinant unchanged. This includes \(m=2\)
in type \(A\).
\end{proof}

\begin{example}[A zero orbit coefficient]
For \(G=D_6\) with negative lengths \(3,3\) we have \(p=2\) and
\(M=V_0\). The proof of Lemma~\ref{Dlead} gives no other term at
that degree. In the permutation module of \(G\) on \(G/\mathfrak S_6\)
the degree-two multiplicity pairing therefore vanishes.
In fact the signed trace there is \(1-q^3\). On restriction to \(\mathfrak S_6\) a bipartition of sizes
\(i,6-i\) gives the induced tensor product from
\(\mathfrak S_i\times\mathfrak S_{6-i}\)
\cite[Appendix~A.2]{CS}. Frobenius reciprocity
\cite[Theorem~13]{Serre} gives sign once if both diagrams
are columns, and zero times otherwise. The column terms of \(F^0\) are
\(x_6+y_6-2q^3x_3y_3\), so half-restriction gives the polynomial stated.
\end{example}

\subsection{Classical supports inside a simply laced diagram}
Let the ambient group be irreducible and simply laced. Suppose the
proper support has only components of types \(A,D\).
The element \(B\) is the sum of the corresponding operators on the
components, so each \(f_E\) on their product is the product of the
corresponding traces.

Choose a point \(v\) with simple-coroot pairings \(0\) on \(J\)
and \(1\) outside it, where \(G=W_J\). The cosets in \(P\)
are the points of \(Wv\).
If an \(A\)-component occurs, apply \eqref{ordinary.coefficient}
with \(z=1\). Proposition~\ref{signs} shows that all first-degree
contributions are nonpositive after pairing with \(P\).
The reflection module of the chosen \(A\)-component with the other
factors trivial occurs with strictly negative coefficient in
the list of the \(f_E\)'s. It also occurs in \(P\). In fact choose
a simple root outside \(J\) adjacent to that component and reflect
\(v\) in it. The resulting point projects nontrivially to the component
space. Its stabilizer fixes this projection, so \eqref{detector}
applies. It follows that \([q]N_C<0\).

With no \(A\)-component the support is a single \(D_m\), since a
finite irreducible diagram has at most one branch. In \(D_4\)
choose a labeling that makes an attached leaf the nonfork leaf
in the usual \(D_m\) coordinates, before assigning cycle lengths.
By Proposition~\ref{signs} we can use \(z=p\). We give the orbit
that makes \(A_p<0\).

Choose a simple root \(\alpha\) outside the support adjacent to it.
In \(D_4\) use the outside root adjoining the chosen leaf. Normalize
all roots to have squared length two, and take a point \(v\) on the
relative interior of the face fixed by the support with
\((v,\alpha)=1\). The stabilizer in \(D_m\) of any orbit point
depends only on the orthogonal projection of that point to its
reflection space. In the usual coordinates the simple roots can be
taken as \(e_{i+1}-e_i\) for \(1\le i<m\) and
\(e_1+e_2\). The ambient diagram is a tree, so \(\alpha\) has just
one neighbor in the support. Its projection is minus the fundamental
weight of that neighbor. If the neighbor is not a fork leaf then
the corresponding fundamental weight is
\(e_{i+1}+\cdots+e_m\) for \(2\le i<m\), so its projection has
both zero and nonzero coordinates. Thus the stabilizer of \(s_\alpha v=v-\alpha\)
preserves a nontrivial set of coordinates.

If the neighbor is a fork leaf and \(m>4\), the projection of
\(\alpha\) has all coordinates of absolute value \(1/2\).
Indeed the two fork weights are
\((\pm e_1+e_2+\cdots+e_m)/2\).
Let \(x\in D_m\) change precisely four coordinate signs.
Then \((x\alpha,\alpha)=2-4/2=0\), and
\[
       s_\alpha x s_\alpha v=v-x\alpha-\alpha .
\]
The projection of this orbit point has four zero coordinates and
\(m-4\) nonzero coordinates. Its stabilizer again has intransitive
permutation projection. In both constructions the stabilizer fixes a
nonzero projection in \(V\), and intransitivity gives a nonzero
vector constant on the coordinate orbits in \(V_0\). By
\eqref{detector} and Proposition~\ref{signs} we obtain \(A_p<0\).
Since \(0<p<2p\), \eqref{ordinary.coefficient} yields
\([q^p]N_C=2A_p<0\).

\keepblock{11\baselineskip}
\section{Exceptional supports}\label{exceptional}
Inspection of the diagrams gives the remaining cases. In \(E_n\)
all supports with only \(A,D\) factors have been treated. The others
are \(E_6\) in \(E_7\), and \(E_6,E_6\times A_1,E_7\) in \(E_8\).
Indeed the branching vertex and the first \(1,2,2\) vertices of the
three arms are forced. The positions of the two extra vertices are
shown in Figure~\ref{fig:E}. We also treat \(F_4,G_2\) below.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.02cm,y=.77cm,every node/.style={font=\small}]
\draw[ink,line width=1pt] (-2,0)--(4,0) (0,0)--(0,1);
\foreach \a/\b in {-2/0,-1/0,0/0,0/1,1/0,2/0}{
\draw[draw=ink,fill=accent] (\a,\b) circle[radius=3pt];}
\foreach \a in {3,4}{\draw[draw=ink,fill=white,line width=.95pt] (\a,0) circle[radius=3pt];}
\draw[accent](-2,-.28)--(-2,-.4)--(2,-.4)--(2,-.28);
\node[anchor=north,text=accent] at (0,-.4) {\(E_6\)};
\node[anchor=south] at (3,.15) {\(i\)};
\node[anchor=south] at (4,.15) {\(j\)};
\end{tikzpicture}
\caption{The diagram of \(E_8\). Adjoining \(i\) to the filled vertices
gives \(E_7\). Adjoining only \(j\) gives \(E_6\times A_1\).}
\label{fig:E}
\end{figure}

In this section \(V\) denotes the reflection module of the connected
support \(G\), complexified when used as a representation. We continue
to write \(P=\mathbb C[W/G]\), with \(W\) the ambient group.
We now reserve \(S\) for a representation.
A spectral gap \(z\) means a lower bound on the
positive eigenvalues of \(B\) in all representations of \(G\).

\keepblock{13\baselineskip}
\subsection{Small eigenvalues of the reflection sum}\label{smallvalues}
Let \(G\) have type \(E_6\) or \(E_7\), rank \(n\) and \(N\) root lines.
Put \(h=2N/n\) and \(S=\operatorname{Sym}^2_0V\), the traceless
symmetric square. We use the character data of Chapuy and Stump
\cite[\S6 and Appendix~B, Tables~27--28 of the preprint]{CS}.
Let \(R_G=\sum_a s_a\), summing over the root lines of \(G\).
On a simple module with character \(\chi\), the scalar of \(D_G\) is
\[
                    e_\chi=N-\frac{\chi(R_G)}{\chi(1)} .
\]
The degree and the final column of those tables thus give all
nontrivial characters with \(e_\chi\le18\) for \(E_6\) and
\(e_\chi\le28\) for \(E_7\).
\[
\begin{array}{c|rrrr|c}
 G &\chi(1)&\operatorname{occ}(\chi)&\chi(R_G)&e_\chi
       &\text{module}\\\hline
 E_6&6&1&144&12&V\\
    &20&2&360&18&S\\
 E_7&7&1&315&18&V\\
    &27&2&945&28&S
\end{array}
\]
Here \(\operatorname{occ}(\chi)\) is the least symmetric power of
\(V\) containing \(\chi\). The entries of occurrence two exhaust the
complement of the invariant metric in their respective symmetric
squares, since \(20=\binom72-1\) and \(27=\binom82-1\).
In particular \(S\) is simple. With \(t=\min_a t_a\) we have
\(B\ge tD_G\), so \(z=ht\) is a spectral gap for an elliptic
element. Equality on a nontrivial simple module is possible only on
\(V\), on vectors fixed by all \(s_a\) with \(t_a>t\).

We also need the action on odd functions on the roots of \(E_7\).
Normalize the roots to have squared norm two and choose one root \(a\)
on each line. In the basis of differences of point masses at \(a,-a\),
\[
            D_G=2hI-\bigl((a,b)\bigr)_{a,b}.
\]
Indeed \(\sum_a aa^{\mathsf t}=hI\) by invariance and trace, so
each line has \(2h-4\) nonorthogonal other lines. Its own reflection
contributes two on the diagonal. For distinct lines orient \(b\) so
that \((a,b)=1\) when the lines are not perpendicular. Then \(s_{a-b}\)
is the unique reflection sending \(a\) to \(b\), and every reflection
moving \(a\) off its line gives such a root. This proves the matrix
formula. The Gram matrix has image isomorphic to \(V\) and acts by
\(h\) there. On the remaining odd functions \(D_G\) acts by \(2h\).

\subsection{The cosets for \texorpdfstring{$E_7$ in $E_8$}{E7 in E8}}
In the $E_8$ coordinates take the root $\rho=\tfrac12\sum_{i=1}^8 e_i$.
Recall that the roots are $\pm e_i\pm e_j$ for $i<j$ and the half
sums with an even number of minus signs. Indeed these are the
vectors of squared norm two in the integral lattice generated by
$\rho$ and the integral vectors of even coordinate sum. They are
closed under root reflections and their number $240$ and the
spanning $D_8$ identify the type. Perpendicular to $\rho$ are
the $56$ differences and $70$ balanced half sums, forming $E_7$
by their number and the spanning $A_7$ \cite[Table~3]{CFW}. Thus the stabilizer of
$\rho$ is conjugate to our $G$, since there is just one standard
$E_7$ subdiagram. The cosets are all the roots of $E_8$. The orbits of the root
stabilizer are the five inner-product levels, of sizes
$1,56,126,56,1$ in order from $2$ to $-2$
\cite[Propositions~1 and~6]{Winter}. As
$G$-sets they give two fixed points, the $126$ roots $R$ of $G$,
and two copies of
\[
 \Lambda=\{\pm(e_i+e_j-\rho/2):i<j\},
\]
by projecting the roots of inner product $1$ or $-1$ with $\rho$.
In fact the roots of inner product $1$ are $e_i+e_j$ and
$\rho-e_i-e_j$, giving both signs of every displayed weight.
Thus each $\lambda+\rho/2$ for $\lambda\in\Lambda$ belongs to the
$E_8$ lattice. The weights have squared norm $3/2$ and integral
pairings with the roots of $G$.

The following are the nonconstant summands, grouped by the value
of $D_G$.
\[
\begin{array}{c|cccc}
 D_G&18&28&30&36\\\hline
 \mathbb C[R]&V&S&0&Z\\
 \mathbb C[\Lambda]&V&S&Y&0
\end{array}
\]
Here $Y$ is the orthogonal complement of the linear functions in
the odd functions on $\Lambda$, and $Z$ that of $1,V,S$ on
$R$. Indeed the odd root calculation above gives $V$ and a
summand of value $36$. On even root functions the same reflection
count gives $36I-((a,b)^2)_{a,b}$. The latter Gram matrix has image
the quadratic functions $1\oplus S$, by simplicity and the nonzero
evaluation of a traceless square. For $\Lambda$ distinct lines have
absolute inner product $1/2$. From a weight $\lambda$ each other
line is reached once by reflection in $\lambda-\mu$ for the choice
$(\lambda,\mu)=1/2$. This difference is a root by the lattice
description, and any moving reflection has this form by integrality
and the norm. Hence on odd functions $D_G$ is $30I-2((\lambda,\mu))$,
taking one weight per line, and on even functions it is the complete
graph Laplacian on $28$ vertices. The nonzero Gram eigenvalue is
$28(3/2)/7=6$ by invariance. The even functions are $1\oplus S$
since the Gram matrix of the squares has diagonal $9/4$ and all
other entries $1/4$, so is invertible.

\keepblock{26\baselineskip}
\subsection{The exceptional data needed}
For $G=E_6,E_7$ we use the ordinary elliptic classes of
\cite[\S\S0.2,~4.3]{unipotent} and \cite[\S\S0.2,~2.3]{smallclasses}. The first two data columns
below are their minimum lengths and characteristic polynomials,
writing $m$ in the factor list for $\Phi_m$. Put $t=\min t_a$
and $H$ equal to the subgroup on the root lines with $t_a>t$.
The column headed $u$ gives their common value of $t_a$, with
one indicated exception. The last columns give a degree $k$ and
a negative upper bound for $A_k$. In the $E_6$ rows $a,b$ are
the multiplicities of $V,S$ in $P$.
\[
\begin{array}{c|r|c|c|c|c|c|c}
 G&\ell&\text{factors}&t&H&u&k&A_k\ \text{at most}\\\hline
 E_6&6&3,12&1/12&1&-&1&-a\\
 &8&9&1/9&1&-&2&-b\\
 &12&3,6^2&1/6&1&-&3&-2b\\
 &14&2^2,3,6&1/6&A_2&1/2&3&-2a-b\\
 &24&3^3&1/3&1&-&4&-3a\\\hline
 E_7&7&2,18&1/18&1&-&1&-3\\
 &9&2,14&1/14&1&-&2&-3\\
 &11&2,6,12&1/12&A_1^3&1/6&3&-1\\
 &13&2,6,10&1/10&A_2&1/6&3&-3\\
 &15&2^3,10&1/10&A_2&1/2&3&-6\\
 &17&2,4,8&1/8&A_1^3&1/4,1/4,1/2&3&-3\\
 &21&2,6^3&1/6&1&-&5&-4\\
 &23&2^3,6^2&1/6&A_2&1/2&4&-6\\
 &25&2,3^2,6&1/6&D_4&1/3&4&-6\\
 &31&2^5,6&1/6&A_5&1/2&5&-17\\
 &33&2^3,4^2&1/4&A_1^3&1/2&5&-9\\
 &63&2^7&1/2&1&-&9&-21
\end{array}
\]
Here $H=1$ means the trivial subgroup, and $\ell$ denotes the minimum
length in the support. In the $E_7$ rows the ambient group is $E_8$.
In the $E_6$ rows the support is exactly $E_6$, with either ambient
group. The product support will be treated separately.
We verify the middle columns. If a root, written in the simple-root basis, is perpendicular
to an eigenspace then it is perpendicular to its Galois conjugates.
Thus $t$ is the reciprocal of the largest cyclotomic order. After
removing all copies of this factor, the remaining polynomial
describes a space containing $U$, the span of the roots of $H$.
Indeed the roots in $H$ are exactly those perpendicular to the
first eigenspace. Thus $H$ is a simply laced parabolic normalized
by $w$, and the roots in its span are precisely its own roots.
The action of $w$ on its roots may be an outer automorphism.
For type $A_j$, $j\ge2$, the full root automorphism group is
$\{\pm1\}\mathfrak S_{j+1}$, since after moving a chamber back
only diagram reversal remains, realized by minus the longest element.
Write $p$ for the number of root lines of $H$ and $s$ for
the number of these lines lying in the $-1$
eigenspace of $w$. A dot or plus between diagram types denotes
a direct product, and an exponent on a diagram denotes repetition.
By the wall count \eqref{wallcount}
\[
                 \sum_{a\text{ in }H}(t_a-t)=\ell/2-Nt .
\]
In particular equality $\ell=2Nt$ forces $H=1$.

In $E_6$ only length $14$ remains. The residual factors are
$3,2^2$, so the two possible later values are $1/3,1/2$ and
$p+s=6$. If $p=4$ the type $A_1^4$ is excluded since a signed
permutation without fixed vectors has only negative cycles, hence
no factor $\Phi_3$. The alternative $A_2+A_1$ gives $s=1$ or $4$,
since the $A_2$ plane has factor $3$ or $2^2$. For $p=5$ the type is
$A_2+2A_1$ with both single axes negated, as a fixed-point-free
interchange of the axes would require factor $4$. For $p=6$ the
options $A_3,2A_2$ both fail. No element of
$\{\pm1\}\mathfrak S_4$ has factors $3,2$ on $A_3$. Swapping
two $A_2$ factors gives opposite eigenvalue pairs, and preserving
them forces one factor to be negated. These counts use the rank
bound four. This leaves $p=s=3$, of type $A_2$ since the negative
eigenspace is a plane.

For $E_7$ the counts for the remaining rows are
\[
\begin{array}{c|c|c|c}
 \ell &\text{residual factors}&\text{line count}&
       \text{factors on }U\\\hline
 11 &2,6&p+4s=3&2,6\\
 13 &2,6&p+5s=3&6\\
 15 &2^3&p=3&2^2\\
 17 &2,4&p+2s=5&2,4\\
 23 &2^3&p=3&2^2\\
 25 &2,3^2&p+s=12&3^2\\
 31 &2^5&p=15&2^5\\
 33 &2^3&p=3&2^3
\end{array}
\]
Here is a way to decide the types and the last column from the
counts. Put $T=V^H=U^\perp$. On $P$ only the three copies of
$V$ can contribute at the lowest positive candidate $18t$,
and there precisely $T$ contributes in each copy. In Lemma~\ref{comparison} take $z=18t$ as in
Section~\ref{smallvalues}. If $18t$ is fractional, the coefficient
in that degree vanishes by polynomiality, so
$0=2A_{18t}=6\operatorname{Tr}(w\mid T)$.

At $11,13$ the counts force $p=3,s=0$. At $15,23,33$ the
three lines all have value $1/2$. In each of these five rows
the alternatives are $A_2,A_1^3$. At $11$ an $A_2$ would leave
factors $12,2$ on $T$ and trace $-1$. Thus we have $A_1^3$.
At $13,15$ an $A_1^3$ would leave factor $10$ and trace $1$,
so both have $A_2$. At $33$ an $A_2$ would leave factors $4^2,2$
and trace $-1$, so we have $A_1^3$. At $23$, $18t=3$ is integral.
But for $A_1^3$ the three axes would give degree
$3+2(1/2-1/6)=11/3$ and trace $-3$ in each $V$. This is below
both $28t$ and $2z$, so again impossible.

At $17$ we have $s\le1$ and rank at most three, which excludes
$p=5$ and gives $p=3,s=1$. Type $A_2$ has no automorphism of order
four, and the $-1$ eigenspace is only a line. Hence $H=A_1^3$.
At $25$ the rank is at most five with $s\le1$. The only options
are $A_4+A_1$ and $D_4$. The former requires factors $3^2$ on
$A_4$, impossible in $\{\pm1\}\mathfrak S_5$ since a permutation
of five letters of order three has a fixed vector on $A_4$.
This leaves $D_4$ with factors $3^2$. At $31$ the fifteen lines in
rank at most five force $A_5$. In particular, in the $A_2$ cases
the plane has angle $\pi/3$ at length $13$ and $\pi$ at lengths
$15,23$ and at length $14$ in $E_6$. Thus all three lines have
$u=1/6$ and $u=1/2$, respectively. This proves both tables of root data.

\subsection{The negative coefficients}
For a connected proper support the coset module contains $V$
and, in type $E_6$, $S$ as well. Indeed choose a point of the
fundamental face with stabilizer $G$, then reflect it in a simple
wall outside the support adjacent to it. The projected vector
$v$ in $V$ is nonzero, and the stabilizer of the resulting point
in $G$ fixes $v$ and, in type $E_6$, its nonzero traceless square
$v\otimes v-\|v\|^2I/n$. Each vector therefore
generates a quotient of that orbit's permutation module. Simplicity
and complete reducibility show that $a,b>0$ in the table.

Write $U$ for the span of the roots of $H$ and $T=V^H$.
Except at length $17$ in $E_7$ we have
\[
             B=tD_G+(u-t)D_H ,
\]
omitting the second term when $H=1$. Both operators commute with
$w$ and each other. A summand with respective eigenvalues $e,f$
contributes at degree $te+(u-t)f$. On $V$ the second operator
vanishes on $T$ and acts on each irreducible component of $U$
by its Coxeter number. For $H=A_2$, the entire restriction of
$S$ splits according to $f$ as
\[
 S_{f=0}\simeq \operatorname{Sym}^2 T,\qquad
 S_{f=3}=U\otimes T\ \oplus\ \operatorname{Sym}^2_0 U.
\]
Indeed the scalar on $U$ is determined by the traceless condition,
and the traceless square of the plane is the two-dimensional
reflection module for $A_2$, as a three-cycle has the two
primitive cube roots there and a reflection interchanges the two
eigenlines. This splitting is preserved by $w$
even if $w|_U$ is outside $H$. We use
$\operatorname{Tr}(w\mid\operatorname{Sym}^2 T)
=((\operatorname{Tr}_T w)^2+\operatorname{Tr}_T(w^2))/2$.

In $E_6$ every target degree $k$ satisfies $k/t\le18$.
At lengths $6,8,12,24$ we have $H=1$ and the required traces
are respectively $-1,-1,-2,-3$ on $V,S,S,V$. For example at
$12$ the traces of $w,w^2$ on $V$ are $1,-3$, giving $-2$ on
$S$. At $14$, $U$ is negated and $T$ has factors $3,6$.
The degree-three contributions are $U$ with trace $-2$ and
$S^H$ with trace $(0^2-2)/2=-1$.

For $E_7$ the multiplicities of the indicated $V,S,Y,Z$ in
$P$ are $3,3,2,1$. At lengths $7,9,63$ the traces are
$-1,-1,-7$ on $V,S,V$. At $23,25,33$ we have $k/t<28$ and
only $U$ contributes. The values of $f$ on $U$ are $3,6,2$,
with traces $-2,-2,-3$, respectively. At $17$ the three axes
in $U$ have degrees $18/8+2(t_a-1/8)$. Only the axis seen at
$1/2$ contributes in degree three, with trace $-1$.

At $13,15,21,31$ the bound $e\le k/t=30$ leaves $V,S,Y$.
For $Y$ only $f=0$ can occur. As $Y$ is the complement of $V$
in the odd weight functions, we have
\[
 \operatorname{Tr}(w\mid Y^H)
 =\tfrac12\bigl(\#(\Lambda/H)^w-\#(\Lambda/H)^{-w}\bigr)
       -\operatorname{Tr}(w\mid T).
\]
Indeed the odd projector on the functions on $H$-orbits is half
the identity minus half the antipodal map. A $w$-fixed orbit
must lie in $U$, since its projection to $T$ is fixed.
\begin{itemize}
\item At $13,15$ no weight lies in the $A_2$ plane. The inverse
Cartan matrix of $A_2$ gives squared norms in $\frac23\mathbb Z$
for its weights, whereas these have squared norm $3/2$.
Also $T$ has factors $10,2$ and trace zero. Hence $Y^H$
contributes nonpositively. At $13$ the degree equation is
$3e+2f=90$. The other contribution comes from $(e,f)=(28,3)$.
Here $U$ has factor $6$, so $U\otimes T$ has trace zero and
$\operatorname{Sym}^2_0 U$ has trace $(1^2-1)/2-1=-1$.
At $15$ the equation $e+4f=30$ selects instead $(18,3)$,
giving $U$ with trace $-2$.
\item At $21$, $H=1$ and $V$ has trace $2$. No weight is fixed
by $w$, so $Y$ has trace at most $-2$ and contributes alone.
\item At $31$, $w=-I$ on $U$, so every $w$-fixed orbit is
also $(-w)$-fixed. Since $T$ has trace $1$, $Y^H$ contributes
at most $-1$ per copy. In $e+2f=30$ a value $f=1$ is impossible
because $D_{A_5}$ acts by at least $6$ on nontrivial simple
modules. Indeed the five negative eigenspaces of the simple reflections
span such a module and have the same dimension, so the scalar is at
least $2\cdot15/5=6$ by taking traces. This leaves $(18,6)$, giving trace $-5$
on $U$ per copy of $V$.
\end{itemize}

\keepblock{7\baselineskip}
\paragraph{The endpoint of the comparison range.}
At length $11$ we have $k=2z=3$. The action of $w$ on the
three axes of $H$ is a negative three-cycle, forced by the factor
$6$. The complement $T$ has factor $12$, hence trace zero.
In every simple module the $z$-eigenspace is zero except in
$V$, where it is $T$. The vanishing of $\Tr(w\mid T)$ is therefore exactly the endpoint
hypothesis of Lemma~\ref{comparison}, so \eqref{ordinary.coefficient}
applies at $2z$. Since the $D_H$-values are $0,2,4,6$ according to the
number of negative signs for the commuting reflections,
$e+f=36$ selects $Z^H$ and the $H$-sign part of $Y$.

No $H$-orbit on $R$ is fixed by $w$. Indeed such an orbit would
lie in $U$, and the only roots there are the six on the three
axes, permuted cyclically as pairs. Moreover $S^H$ has trace zero.
The scalar constraint subtracts one from the trace on the direct
sum of the three axis squares and $\operatorname{Sym}^2 T$.
The axis squares have trace zero, whereas $\operatorname{Sym}^2 T$
has trace $(0^2+2)/2=1$ by the factor $12$. As $V^H=T$ has trace
zero, subtracting $1,V,S$ from the root functions gives trace
$-1$ on $Z^H$.

For the other term, only free $H$-orbits on $\Lambda$ can support
an alternating function. Otherwise a zero axis coordinate gives a
fixing reflection. Each free orbit supports one alternating line,
and passing to odd functions groups each orbit with its opposite.
A contribution to the trace requires $w$ to preserve this pair,
forcing the projection to $T$ to vanish since $T$ has neither
eigenvalue $1$ nor $-1$. In $U$ all three coordinates of a weight
in the orthogonal root basis must be $\pm1/2$, by integrality and
the norm $3/2$. Such an orbit is its own opposite and its alternating
function is proportional to the product of the three signs. A
negative three-cycle acts by $-1$ on it. As $V$ contains no
$H$-sign line, the contribution from $Y$ is nonpositive.

All the stated bounds now follow. For $E_6\times A_1$ inside
$E_8$, take degree one. The operator $B$ adds across factors,
each with gap at least one. Thus a contributing module has just
one nontrivial factor. The $A_1$ factor contributes negatively,
and the $E_6$ factor can contribute only in its Coxeter case,
also negatively. The adjacent outside wall gives the required
$A_1$ constituent by projecting the orbit point to that factor.
Every $k$ used is strictly below $2z$ except at length $11$
as treated above.

\subsection{The remaining small supports}
In $F_4,G_2$ the supports made of $A_1,A_2$ factors have only
Coxeter elements in each factor. The first degree is one, contributed
by the reflection modules with trace $-1$, and at least one is present
by the same adjacent-wall argument. Indeed $B=D_G/h$ on each
such factor. The only remaining proper connected supports are
$B_2,B_3$ in $F_4$, using the symmetry of the Coxeter diagram.

For $B_2$ the nonconstant $D_G$-values are $4$ on $V$ and on the
two separate signs of permutations and coordinate changes, and $8$
on their product. Indeed the four linear characters and the two-dimensional
reflection module exhaust the simple modules, since $4\cdot1^2+2^2=8$. The scalars follow
by taking traces on the two pairs of conjugate reflections.
For a negative two-cycle take degree one with $B=D_G/4$. The trace on $V$ is
zero and on both signs it is $-1$. For $-I$ take degree two with $B=D_G/2$.
The traces are $-2,1,1$. On any nontrivial orbit in $W/G$
the stabilizer is either trivial or a single reflection, since
it fixes a nonzero projected point. The multiplicities on such
an orbit are respectively $(2,1,1)$ or $(1,1,0)$ up to exchanging
the signs, which gives strict negativity in both cases. The adjacent
outside wall ensures a nontrivial orbit.

For \(B_3\subset F_4\), use the coordinates in Section~\ref{foundations}.
The roots perpendicular to \(e_4\) form a \(B_3\) system, and
\(G\) is the stabilizer of \(e_4\). The orbit consists of all \(24\)
short roots. Indeed signed permutations are transitive on the axes
and on the half sums separately, and a reflection in a half sum
joins them. Under \(G\) there are two fixed points, the six vectors
\(\pm e_i\) for \(1\le i\le3\), and two cubes distinguished by the
last coordinate. The six vectors give \(\mathbf1\oplus V_0\oplus V\)
by separating even and odd functions. Here \(V_0\) is the zero-sum
permutation space on three indices. On a cube the square-free
coordinate monomials of degrees \(0,1,2,3\) span, respectively,
\(\mathbf1,V,F,\chi\), where this defines \(F\) and \(\chi\).

On degree \(j\) the scalar of \(D_G\) is \(2j(4-j)\). Each index
present contributes two from sign changes. Each pair with just one
index present contributes two, since the ordinary and signed
interchanges cancel in the sum of reflections. On \(V_0\) we have
\(D_G=2\sum_{i<j}(1-(ij))=6I\) by the zero-sum condition. This is also a lower bound for
every positive eigenvalue of \(D_G\). Indeed, on a nontrivial simple
module with an invariant inner product, the negative eigenspaces of
the three simple reflections span, since their common orthogonal
complement is fixed pointwise. If their dimensions are \(a,b,b\), starting with the
sign change, then the dimension is at most \(a+2b\) and the trace
of \(D_G\) is \(6a+12b\).

\keepblock{11\baselineskip}
The table gives the nonconstant summands of \(P\) and the traces
of \(w\) on one copy in two of the three elliptic cases.
\[
\begin{array}{lrrrr}
\toprule
 & V_0 & V & F & \chi\\
\midrule
\text{Multiplicity in }P &1&3&2&2\\
D_G\text{ scalar}&6&6&8&6\\
\text{Negative three-cycle}&-1&0&0&-1\\
-I&2&-3&3&-1\\
\bottomrule
\end{array}
\]
A negative three-cycle fixes no index or two-element subset, and
its cube is \(-I\). Its \(-1\)-eigenline has three nonzero
coordinates, so it is not a root line. All \(t_a\) are thus
\(1/6\) for this cycle and \(1/2\) for \(-I\). Reading the
columns of scalar six gives \(A_1=-3\) and \(A_3=-9\), respectively.

For negative lengths \(2,1\), only the singleton axis has angle
fraction \(1/2\), all other lines having fraction \(1/4\).
Writing \(s\) for the sign change on that axis gives
\(B=(D_G+1-s)/4\). At degree two each \(V\) contributes \(-1\)
on the singleton, each \(\chi\) contributes \(1\), and each \(F\)
contributes \(-1\) on the monomial of the other two indices.
Thus \(A_2=-3+2-2=-3\). We may take \(z=6\min_a t_a\) for \(B_3\)
and \(z=4\min_a t_a\) for \(B_2\). Since each chosen degree is
strictly below \(2z\), \eqref{ordinary.coefficient} gives a negative
coefficient of the ambient trace. For instance, in the last case
\([q^2]N_C=-6\).

\par\medskip
\noindent\begin{minipage}{\linewidth}
\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Every nonidentity nonelliptic class has a nonempty proper support.
Section~\ref{mixed} gives the claims in the classical types.
For the remaining diagrams, Section~\ref{parabolic} and the cases
above give a negative coefficient on each such support.
The positive \(n\)-cycle and the criterion for all-negative
classes were established in Sections~\ref{tableaux}--\ref{arithmetic}.
\end{proof}
\end{minipage}
\par

\pdfbookmark[1]{References}{references}

\end{document}